\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}\usepackage[T1]{fontenc}\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,float,geometry,xcolor,calc,enumitem}

\usepackage[unicode]{hyperref}
\providecommand{\latinfont}{\rmfamily}
\DeclareUnicodeCharacter{2071}{\ensuremath{{}^{i}}}
\DeclareUnicodeCharacter{1D43}{\ensuremath{{}^{a}}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\usepackage{indentfirst}
\hypersetup{colorlinks=true,allcolors=black,breaklinks=true,pdftitle={Nonexistence of Butson-type Hadamard matrices},pdfauthor={Xi Ge, Zihong Tian}}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\BH}{\operatorname{BH}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\SzoName}{{\latinfont Szöll{\latinfont ő}si}}

\newcommand{\ep}{\varepsilon}

\definecolor{ink}{HTML}{000000}
\definecolor{sea}{HTML}{000000}
\definecolor{navy}{HTML}{000000}
\definecolor{teal}{HTML}{000000}
\definecolor{graytext}{HTML}{000000}

\providecommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\newcommand{\SupplementDOI}{10.5281/zenodo.25866483}

\begin{document}
\begin{center}{\LARGE\bfseries Nonexistence of Butson-Type Hadamard Matrices}\par\vspace{0.65em}{\large Xi Ge\qquad Zihong Tian}\par\end{center}
  
\begin{abstract}
This paper studies the nonexistence of Butson-type Hadamard matrices, focusing on phases that are products of powers of two distinct primes and on phases having a prime power on one side. Combining decompositions of vanishing sums of roots of unity, phase projections, joint difference counting for common multiplicities, determinant norms over cyclotomic fields, and rank constraints over finite fields, we establish a series of nonexistence criteria.

First, for any distinct primes $p,q$ and positive integers $a,b$, we prove that
$
\mathrm{BH}(p+q,p^aq^b)
$
does not exist, answering a previously open question concerning such matrices. Further, suppose $p>q\geq5$. We prove that when $1\leq s\leq4$,
$
\mathrm{BH}(p+sq,p^aq^b)
$
do not exist and give exclusion conditions for $s=5,6$. For $7\leq s<p$, we prove that existence requires
$
p\leq(s-3)^2+3.
$
When $q=5$, we obtain the further linear upper bound
$
p\leq\max\left\{6s,\frac{19s}{3}-6\right\}.
$
Moreover, for any distinct primes $p>q\geq5$, we prove that for sufficiently large $s$ existence must satisfy the uniform asymptotic upper bound
$
p\leq s^2-
\left[
\left(\frac{2048}{27}\right)^{1/4}
-\varepsilon
\right]s^{3/2},
$ where $\varepsilon>0$ is arbitrary and the threshold for $s$ depends only on $\varepsilon$.

For phases with a prime power on one side, we show that for every prime $p\geq5$ and positive integer $a$,
$
\mathrm{BH}(2p+6,3p^a)
$
does not exist; we also prove that when $3\leq s<p$, a necessary condition for the existence of $\mathrm{BH}(2p+3s,3p^a)$ is
$
2p+3s<3s^2+4s+3.
$ We further exclude several specific parameters and their associated one-sided prime-power phases. In particular, among the $273$ parameter pairs satisfying $p>3$, $2\leq s<p$ and $p+3s\leq100$, at least $261$ corresponding matrices do not exist.

These results reveal connections between decompositions of vanishing sums of roots of unity, row and column projection structures, and arithmetic constraints over cyclotomic fields, providing new approaches to nonexistence for the two types of phases considered.
\end{abstract}
 
\section{Introduction}
Hadamard matrices form an important class of matrices in combinatorics, with wide applications in combinatorial designs, error-correcting codes, communications and cryptography, and quantum information \cite{TZ}. Generalizing the entries of a real Hadamard matrix from $\{1,-1\}$ to complex numbers on the unit circle yields complex Hadamard matrices. In 1962, Butson \cite{Butson} introduced a class of complex Hadamard matrices whose entries are roots of unity, namely Butson-type Hadamard matrices.

Let $n,h$ be positive integers and write $\zeta_h=\exp(2\pi\mathrm i/h)$ and $\mu_h=\langle\zeta_h\rangle$. If all entries of a complex matrix $H$ of order $n$ belong to $\mu_h$ and satisfy
\begin{equation}\label{def:BH}
 HH^*=nI_n,
\end{equation}
where $H^*$ denotes the conjugate transpose of $H$ and $I_n$ is the identity matrix of order $n$, then $H$ is called a Butson-type Hadamard matrix, denoted by $H\in\BH(n,h)$. Here $h$ is the allowed phase number; not all $h$th roots of unity need occur. In particular, real Hadamard matrices correspond to $h=2$. Discrete Fourier matrices and Kronecker products provide two classical examples, as well as basic existence results and recursive construction methods for Butson-type Hadamard matrices \cite{TZ,SWX}. Moreover, these matrices are special cases of complex generalized weighing matrices, which can be used to construct Hermitian self-orthogonal codes over finite fields and quantum error-correcting codes \cite{Egan}. Determining the existence of Butson-type Hadamard matrices of different orders and phase numbers is therefore of theoretical and practical significance.

Numerous existence results are known for Butson-type Hadamard matrices. Their nonexistence has likewise been investigated using algebraic number theory, vanishing sums of roots of unity, matrix classification and combinatorial structures. De Launey \cite{deLauney} used algebraic number theory to study the nonexistence of generalized weighing matrices; Brock \cite{Brock} obtained necessary conditions for generalized Hadamard matrices via Hermitian congruences over cyclotomic fields. For $H\in\BH(n,h)$ we have $|\det H|^2=n^n$ and $\det H\in\mathbb Z[\zeta_h]$, so norm equations over cyclotomic fields provide important arithmetic obstructions. In 1997, Haagerup \cite{Haagerup} proved that every complex Hadamard matrix of order five is equivalent to the Fourier matrix of order five, implying that $\BH(5,h)$ exists if and only if $5\mid h$. In 1999, Schmidt \cite{SchmidtDescent} developed field descent for cyclotomic integers, using multiplication by roots of unity to characterize the relevant subfield under a fixed absolute-value condition, a powerful tool for norm obstructions. In 2000, Winterhof \cite{Winterhof} studied nonexistence for prime-power phases and their doubles, proving that if $p$ is a prime satisfying $p\equiv 3\pmod 4$ and $a\ge 1$, and the odd integer $n$ has a prime divisor that is a quadratic nonresidue modulo $p$ and occurs to an odd exponent, then neither $\BH(n,p^a)$ nor $\BH(n,2p^a)$ exists. In the same year, Lam and Leung \cite{LL} established a decomposition theory for vanishing sums of roots of unity. In particular, for distinct primes $p,q$ and positive integers $a,b$, existence of $\BH(n,p^a q^b)$ with $n>1$ implies $n=up+vq$ for nonnegative integers $u,v$. However, this necessary condition always holds for $n=p+q$ and, more generally, for $n=p+sq$, and hence cannot directly establish the nonexistence of such matrices.

In 2009, Banica, Bichon and Schlenker \cite{BBS} used the parity of row differences to prove that for every odd prime $p$ and positive integer $b$, $\BH(p+2,2p^b)$ does not exist. In 2016, Hiranandani and Schlenker \cite{HS} obtained nonexistence results for matrices of order $p+q$ and phase $pq$ for distinct primes satisfying $p,q\ge 5$ under additional structural assumptions, and posed the general nonexistence question for $\BH(p+q,pq)$. In 2020, Lampio, {\latinfont Östergård} and \SzoName{} \cite{Lampio} used computer-assisted exhaustive enumeration to prove the nonexistence of matrices including $\BH(8,15)$, $\BH(11,10)$, $\BH(11,14)$ and $\BH(11,15)$, resolving several small-parameter cases beyond classical necessary conditions. In 2025, Egan \cite{Egan} surveyed necessary conditions for complex generalized weighing matrices, construction methods and developments for small parameters. In 2026, Czifra, Matolcsi and \SzoName{} \cite{CMS} established a new nonexistence criterion based on positive-definite functions on finite groups: for a prime satisfying $p\equiv 1\pmod 4$, $\BH(p+1,2p)$ does not exist. They also gave alternative proofs of the nonexistence of $\BH(p+2,2p)$ and $\BH(5,12)$. However, their criterion does not exclude the known impossible case $\BH(8,15)$, nor matrices of order eight with phase numbers that are positive multiples of 15. In the same year, Bruzda, Czifra, Nagy and \SzoName{} \cite{BCNS} investigated the three-phase projection structure of $\BH(p+3s,3p)$ when $p\equiv 2\pmod 3$ and $2\le s<p$ in a preprint, deriving common multiplicity equations from the Gram matrices of the projections. Their Theorem 3.3 further states that if $p\equiv 2\pmod 3$, $n=p+3s$, $\sqrt{4p+5}\le 2s-3\le 2p-5$, $k=(n-1-\sqrt{(n-1)(n-4s+3)})/2$ is an integer, $4s-3$ is not a perfect square, and the unique nonincreasing nonnegative integer solution of the multiplicity equations $u+v+w=n$ and $uv+uw+vw=s(n-1)$ is $(n-k-1,k,1)$, then $\BH(n,3p)$ does not exist. This result uses spectral conditions for strongly regular graphs to exclude $\BH(17,15)$; the authors also exclude $\BH(16,15)$ using projection classification and finite-field lifting and establish the nonexistence of $\BH(50,87)$.

Overall, these projection methods primarily apply to matrices with phase $3p$, with results restricted by congruence conditions on the primes and by the projection structure. The central problems of this paper are to prove the nonexistence of $\BH(p+q,pq)$ without additional structural assumptions, to further characterize the nonexistence of $\BH(p+sq,p^a q^b)$ for arbitrary phases given by products of two distinct prime powers, and to establish general necessary conditions linking the primes $p,q$ and the integer $s$.

We combine decompositions of vanishing sums of roots of unity, phase projections, integer lifting and joint difference counting. First, we prove that for any distinct primes $p,q$ and positive integers $a,b$ there is no
\[
\BH(p+q,p^a q^b).
\]
This answers the open problem posed in \cite{HS} and extends the phase condition of the original problem to general products of two distinct prime powers. Further, for distinct primes $p>q\ge 5$, positive integers $a,b$ and $1\le s<p$, we obtain the following: when $s\le 4$, $\BH(p+sq,p^a q^b)$ does not exist; when $s=5,6$, such matrices do not exist apart from a few parameters not excluded by the theorem; when $s\ge 7$, their existence requires $p\le (s-3)^2+3$. In particular, for $q=5$ there is the sharper linear bound $p\le \max\{6s,19s/3-6\}$. For any distinct primes $p>q\ge 5$ satisfying the hypotheses, and arbitrary $\varepsilon>0$, for sufficiently large $s$ we establish the uniform upper bound
\[
 p\le s^2-\big((2048/27)^{1/4}-\varepsilon\big)s^{3/2}.
\]

For phases of the form $3p^a$, let $p\ge 5$ be prime and $a$ a positive integer. We prove the nonexistence of $\BH(2p+6,3p^a)$ and give the necessary condition for existence of $\BH(2p+3s,3p^a)$ when $3\le s<p$: $2p+3s<3s^2+4s+3$. Using determinant congruences and joint difference counting, we further exclude $\BH(25,3\cdot 7^a)$, $\BH(31,3\cdot 13^a)$, $\BH(40,3\cdot 13^a)$, $\BH(55,7\cdot 13^a)$ and $\BH(68,3\cdot 29^a)$ ($a\ge 1$). Combining existing necessary conditions with our new criteria, among all 273 parameter pairs with prime $p>3$, $2\le s<p$ and $p+3s\le 100$, at least 261 corresponding matrices $\BH(p+3s,3p^a)$ do not exist for any positive integer $a$.

Section 2 introduces the preliminaries, Section 3 establishes the main necessary conditions, Sections 4--6 discuss nonexistence by matrix type, and Section 7 concludes with open questions. Detailed proofs, complete parameter lists and verification programs are given in the supplementary material \cite{Supplement}.

\section{Preliminaries}
\label{sec:prelim}

Let $I_n$ denote the identity matrix of order $n$, and let $J_n$ be the all-ones matrix of order $n$. For a Butson-type Hadamard matrix $H$, orthogonality $HH^*=nI_n$ implies $H^*H=nI_n$; thus the sum of entrywise quotients of any two distinct rows (or columns) is zero.

\begin{definition}\label{def:equiv}
Two matrices $\BH(n,h)$ are called equivalent in this paper if one can be transformed into the other by row and column permutations and by multiplying individual rows and columns by roots of unity in $\mu_h$ and $\mu_h$, respectively.
\end{definition}

This equivalence relation follows the standard operations for complex Hadamard matrices \cite{TZ}, except that all row and column phase factors must lie in the allowed group of roots of unity $\mu_h$. These transformations amount to multiplication on the left and right by suitable unitary matrices and preserve the defining conditions of Butson-type Hadamard matrices. The phase normalizations below use only these equivalence operations. Entrywise complex conjugation and Galois automorphisms of the cyclotomic field also preserve the Butson-type Hadamard property: they map $\mu_h$ to itself and commute with conjugate transposition. Such transformations may be used to study existence and phase multiplicities but are not generally equivalence operations in the sense of Definition \ref{def:equiv}.

We write $\mathbb Z_m=\mathbb Z/m\mathbb Z$ for the residue class ring modulo $m$ and $C_m$ for its additive cyclic group; $\mathbb Z_m^\times$ denotes its multiplicative group of units, and $\ord_m(u)$ denotes the multiplicative order of the unit $u$ modulo $m$. Let $\Phi_m$ denote the $m$th cyclotomic polynomial and $\varphi(m)$ Euler's totient function. For a prime $\ell$, the discrete valuation $v_\ell(m)$ is the exponent of the prime factor $\ell$ in a nonzero integer $m$. Our conventions for cyclotomic fields, decomposition groups and complex conjugation follow \cite{Washington}.

For a prime power $Q$, let $\mathbb F_Q$ be the field with $Q$ elements; $\mathbb Q,\mathbb R,\mathbb C$ denote the fields of rational, real and complex numbers, respectively.
For a number field $F$, $\mathcal O_F$ denotes its ring of integers; for a finite extension of number fields $K/F$, $N_{K/F}$ is the relative norm,
$
N_{K/F}(z)=\prod_{\sigma}\sigma(z),
$ 
where the product runs over all embeddings $\sigma\colon K\hookrightarrow\mathbb C$ fixing $F$. Elements of $\mathbb Z[\zeta_3]$ are Eisenstein integers, whose norm is $z\bar z$. A Frobenius automorphism at an unramified prime $\ell$ induces the $\ell$th power map on the residue field. For a matrix $V$, $\|V\|_F^2=\sum_{i,j}|V_{ij}|^2$ is its squared Frobenius norm. The notation $[P]$ denotes the indicator of the proposition $P$; the Hamming distance between two words of equal length is the number of coordinates at which they differ. An exact cover is a selection of subsets from a given family such that every element to be covered occurs exactly once.

Throughout, indexed group operations are carried out in the corresponding group; the support of a vector $v$ is $\supp v=\{t:v_t\neq 0\}$; $\ind{E}$ denotes the indicator of the condition $E$; and the rank of a matrix is computed over the indicated number field or finite field. In particular, if $n=p+sq$ and $1\le s<p$, then $q\nmid n$ and $p\nmid n$.

For a complex matrix $A$, $AA^*$ and $A^*A$ are the row and column Gram matrices, respectively. $A\otimes B$ denotes the Kronecker product, and $\bigoplus$ denotes the matrix direct sum. A square matrix with exactly one nonzero entry in each row and column is a monomial matrix. A square matrix $C$ of order $m$ with zero diagonal, off-diagonal entries of modulus one and satisfying $CC^*=(m-1)I_m$ is called a complex conference matrix \cite{EtTaoui}.

\begin{definition}\label{def:cycle}
Let $h$ be a positive integer and $r\mid h$ a prime. A $r$-cycle is a set of $r$ distinct elements of $\mu_h$ forming a coset of a subgroup of order $r$. The sum of the elements in this coset is zero. This terminology follows the prime-order coset decomposition framework of Lam and Leung \cite{LL}.
\end{definition}

\begin{definition}\label{def:projection}
Let $p,q$ be distinct primes and $a,b\ge 1$. Every $p^a q^b$th root of unity has the unique representation
\[
\zeta_{p^a}^{x}\zeta_{q^b}^{y},\qquad x\in C_{p^a},\ y\in C_{q^b}.
\]
If the entries of a matrix are decomposed in this way, the matrices formed by the first and second components are called the corresponding phase projections. We use this decomposition to study row and column differences; this projection by entrywise powers is discussed in \cite{BCNS}.
\end{definition}

\begin{lemma}\label{r16:lift}
Let $D$ be an integer matrix and $q$ a prime. If
$\operatorname{rank}_{\mathbb F_q}D=\operatorname{rank}_{\mathbb Q}D$,
then every kernel vector modulo $q$ can be lifted to an integer kernel vector.
\end{lemma}
\begin{proof}
Let $r$ be the common rank over the two fields. The assertion is immediate when $r=0$. Otherwise take an $r$-order minor of $D$ that is invertible modulo $q$, using its rows and columns to determine the principal equations and variables. Choose integer lifts of the corresponding entries of the given kernel vector modulo $q$ for the remaining variables, and solve the principal equations. The minor is invertible over $\mathbb Q$; the resulting rational solution has denominators coprime to $q$. Since the principal equations have a unique solution modulo $q$, all the variables reduce modulo $q$ to the original kernel vector. Because $\operatorname{rank}D=r$, all the remaining equations are linear combinations of the principal equations over $\mathbb Q$ and are also satisfied. Choose a common multiple $d$ of the denominators, with $(d,q)=1$; choose an integer $t$ such that $dt\equiv1\pmod q$, and multiply the resulting vector by $dt$. This gives an integer kernel vector with the same reduction modulo $q$.
\end{proof}

\begin{lemma}\label{r16:minor}
Let $D$ be an $0,1$ matrix whose columns are divided into three groups, with at most one $1$ in each group in any row. For any minor of order $l$, let the group with the fewest columns contain $j$ columns. Then the absolute value of the minor is at most the product of the numbers of nonzero entries in these $j$ columns (when $j=0$, the empty product is $1$).
\end{lemma}
\begin{proof}
For a minor of order $l$, choose the group containing the fewest columns, say $j\le l/3$ columns. Expand along these $j$ columns; the available sets of rows for the respective columns are disjoint. After deleting this group and changing the sign of one of the remaining groups, the remaining matrix has at most one $1$ and one $-1$ in each row. Thus the remaining minors lie in $0,\pm1$ (expand along sparse rows, or else the sum of all column vectors is zero). The absolute value of the original minor of order $l$ is therefore at most the product of the numbers of nonzero entries in these $j$ columns, with empty product $1$.
\end{proof}

\section{Necessary conditions for the existence of Butson-type Hadamard matrices}\label{sec:necessary}

This section develops several necessary conditions for the existence of Butson-type Hadamard matrices used below. We first consider phase projections associated with individual prime-order subgroups and their counting properties, then establish determinant constraints, parameter upper bounds and rank restrictions.

\subsection{Phase projections}\label{sec:cycle}\label{sec:triangle}

\begin{lemma}\label{r16:cycle}
Let $p,q$ be distinct odd primes, $a,b\ge 1$, $1\le s<p$ and $n=p+sq$. If $H=(H_{ij})\in\BH(n,p^a q^b)$ and $H_{ij}=\zeta_{p^a}^{x_{ij}}\zeta_{q^b}^{y_{ij}}$, the positions corresponding to the entrywise quotients of any two distinct rows or columns of $H$ can be partitioned into one $p$-cycle $P$ and $s$ $q$-cycles $Q_1,\ldots,Q_s$. On $P$, exponent differences of the $p^a$ component traverse a coset of a subgroup of order $p$, while exponent differences of the $q^b$ component are constant. On each $Q_j$, exponent differences of the $p^a$ component are constant, while those of the $q^b$ component traverse a coset of a subgroup of order $q$.
\end{lemma}
\begin{proof}
By the group-ring decomposition result of Lam and Leung \cite{LL} for two prime factors, when the phase number $p^a q^b$ has precisely two distinct prime factors, a vanishing sum of roots of unity with nonnegative integer multiplicities decomposes into full cosets of prime-order subgroups. Hence the positions of the entrywise quotients of any two distinct rows or columns can be partitioned, with multiplicities, into $u$ $p$-cycles and $v$ $q$-cycles satisfying $up+vq=p+sq$. The constraints $u,v\ge 0$ and $1\le s<p$ imply $v=s+tp$ and $u=1-tq$; by $u\ge0$ we have $t\le0$, while $v\ge0$ and $s<p$ give $t\ge0$, so $t=0$ and therefore $u=1,\ v=s$. Under the unique decomposition given by the Chinese remainder theorem, the subgroup of order $p$ corresponds to $p^{a-1}C_p$ in $C_{p^a}$, with zero component in $C_{q^b}$; the subgroup of order $q$ is analogous. This proves the distribution of exponent differences on each block. The partition need not be unique, and different blocks may correspond to the same coset.
\end{proof}

Take the difference of row $i$ minus row $j$ (analogously for columns). For each ordered pair of distinct rows, denote by $c_{ij}$ the constant $y$-difference on $P$ in Lemma \ref{r16:cycle}. As $s<p$, only the constant value on $P$ can occur at least $p$ times in the projection; this constant is independent of the chosen decomposition.

We now ask whether both the row-pair and column-pair constants satisfy
\begin{equation}\label{eq:triangle-relation}
 c_{ij}+c_{jk}+c_{ki}=0
\end{equation}
(with $i,j,k$ pairwise distinct). We refer to this relation for both row and column constants as triangle consistency.

\begin{lemma}\label{r16:triangle}
Retain the hypotheses of Lemma \ref{r16:cycle}. If $p>s^2+2s$, $p>2sq$ or $b=1$, the row and column constants satisfy relation \eqref{eq:triangle-relation}. Provided this relation holds, row and column phase normalization makes all $y$ differences on $P$ zero. The normalized matrix $A=(\zeta_{q^b}^{y_{ij}})$ satisfies
\begin{equation}\label{nine-eq:gram}
AA^*=A^*A=sq\,I+p\,J,
\end{equation}
where $J$ is the all-ones matrix, and $AJ=JA=\alpha J$ and $\alpha\bar\alpha=R=pn+sq$.
\end{lemma}
\begin{proof}
Choose any three rows and consider the three directed row differences $12,23,31$, subtracting from each its corresponding constant $y$ on $P$. The original directed exponent differences sum to zero at each position; after adjustment the sum of the three exponents at every position is the same constant $\delta=-(c_{12}+c_{23}+c_{31})\in C_{q^b}$. If $\delta\neq 0$, no position belongs to all three $P$.

Fix the $P$ block corresponding to one edge. If exactly one of the other two edges corresponds to $Q$, the adjusted $y$ difference of that $Q$ must equal $\delta$. The $y$ differences on each $Q$ block are distinct, so the two choices of edge together contribute at most $2s$ positions. If both other edges correspond to $Q$, the $x$ constants on the two blocks determine the $x$ difference of the fixed edge, since the original $x$ differences sum to zero. The $x$ differences within the same $P$ are distinct, so each pair of such $Q$ blocks shares at most one position. There are at most $s^2$ such positions in total. The $P$ of the fixed edge contains $p$ positions, yielding $p\le s^2+2s$.

If $\delta\neq 0$, count membership in the $P$ sets on the three edges, using that no position belongs to all three $P$, to obtain $3p\le 2n$, that is, $p\le 2sq$.

We now verify that the normalization is possible when the row and column constants satisfy \eqref{eq:triangle-relation}. By $c_{ji}=-c_{ij}$, taking the first row as reference gives row-pair constants satisfying $c_{ij}=c_{i1}-c_{j1}$. Multiplying row $i$ by the appropriate phase to cancel $c_{i1}$ makes all $y$ differences of row pairs zero on $P$. The column normalization is analogous and does not disturb the normalized row differences. Moreover, if $b=1$, the sum of the $y$ exponents on each $Q$ is zero. Summing the three row differences positionwise gives congruence $n\delta\equiv 0\pmod q$. Together with $q\nmid n$, this implies $\delta=0$; relation \eqref{eq:triangle-relation} follows, and the normalization is valid for all $1\le s<p$.

After normalization, the projection sum on each $Q_j$ is zero, while that on $P$ is $p$, giving equality \eqref{nine-eq:gram}.
Associativity $A(A^*A)=(AA^*)A$ gives $AJ=JA$, so each row and column of $A$ has the same sum $\alpha$ satisfying $\alpha\bar\alpha=R=pn+sq$.
\end{proof}

When relation \eqref{eq:triangle-relation} fails, we use a local phase-reduction argument. Fix the parameters $p,q,s,a$. If three rows or columns have directed constants whose sum is nonzero, consider local three-edge configurations satisfying the same block condition and positionwise constraint, and choose the smallest $b$ among them. Subtract from the $y$ differences on each edge the corresponding constant on $P$, and denote the adjusted positionwise sum by $\delta\neq 0$. The $x$ differences on the three edges still sum to zero at every position. The $y$ difference on each $P$ is zero, while the $y$ difference on each $Q$ traverses a coset of a subgroup of order $q$. Summing modulo $q$, the sum of exponents of each $Q$ is zero: for $b=1$ it is the sum of all residues; for $b>1$ it is a sum of $q$ identical residues. Hence congruence $n\delta\equiv 0\pmod q$ holds, giving $q\mid \delta$ and necessarily $b\ge 2$.

For each edge, introduce one variable for each nonzero residue modulo $q$ that occurs, and none for zero. Construct an integer matrix $D_0$ with one row for each occurring zero-sum triple of residues from the three edges, and one column for each nonzero residue, with coefficient 1 in the corresponding positions. If its rank modulo $q$ equals its rational rank, Lemma \ref{r16:lift} lifts the residues to an integer kernel vector of $D_0$. From each $Q$ block subtract the integer lift corresponding to its edge and residue (zero residues are unchanged), then divide by $q$ using isomorphism $qC_{q^b}\cong C_{q^{b-1}}$. The values on all $P$ remain zero; every $Q$ still traverses a coset of a subgroup of order $q$; the $x$ differences and block structure are unchanged, and the positionwise sum becomes the nonzero element $\delta/q$, contradicting minimality of $b$. Lemma \ref{r16:minor} and the three-edge intersection counts bound the number of nonzero variables; thus only finitely many remaining local configurations require kernel-lifting checks. This phase reduction concerns the local three-edge configuration only; it need not extend to a complete matrix.

\begin{lemma}\label{lem:projection}
Let $p,q$ be distinct odd primes, $a\ge1$, $1\le s<p$ and $n=p+sq$. If $H\in\BH(n,p^a q)$, write $H_{ij}=\zeta_{p^a}^{x_{ij}}\zeta_q^{y_{ij}}$. Equivalence operations make all row and column sums of both exponent components zero. For any two rows or columns the $y$ difference on the corresponding $P$ is zero, and the $x$ difference traverses a coset of a subgroup of order $p$. On each $Q$ the $x$ difference is constant and the $y$ difference traverses $\mathbb{Z}_q$. Set $A=(\zeta_q^{y_{ij}})$. Then
\begin{equation}\label{eq:gram}
AA^*=A^*A=sq\,I+p\,J,\qquad AJ=JA=\alpha J.
\end{equation}
All rows and columns share the same phase multiplicity vector $(a_0,\ldots,a_{q-1})$, satisfying
\begin{align}
\sum_i a_i&=n,\label{eq:sum}\\
C_0=\sum_i a_i^2&=n^2-s(q-1)(n-1),\label{eq:c0}\\
C_t=\sum_i a_i a_{i+t}&=s(n-1)\quad(t\not\equiv0\pmod q).\label{eq:ct}
\end{align}
where subscripts are modulo $q$ and every $a_i$ is a nonnegative integer.
\end{lemma}
\begin{proof}
Since $n$ and $p^a q$ are coprime, in the corresponding residue rings subtract the row and column means from each exponent and add the overall mean. This alters only row and column phases and makes every row and column exponent sum zero for each component. By Lemma \ref{r16:cycle}, projection of any row or column difference onto $\mathbb{Z}_q$ consists of $s$ full $q$-cycles and $p$ copies of a constant $c$. Its exponent sum is $pc=0$. Since $p,q$ are distinct primes, $c=0$ follows. Lemma \ref{r16:cycle} likewise gives the structure of the $x$ differences, yielding $AA^*=A^*A=sq\,I+p\,J$.

Associativity $A(A^*A)=(AA^*)A$ gives $AJ=JA$, so there is a constant $\alpha$ such that all row and column sums equal $\alpha$, with $|\alpha|^2=sq+pn$. For multiplicity vectors $(a_i),(b_i)$ of any two rows or columns, we have $\sum_i(a_i-b_i)\zeta_q^i=0$ and $\sum_i(a_i-b_i)=0$. The cyclotomic polynomial for the prime $q$ is $\Phi_q(X)=1+X+\cdots+X^{q-1}$, so the difference polynomial is a constant multiple of $\Phi_q(X)$. Evaluating at $X=1$ makes this constant zero; thus all rows and columns have the same multiplicity vector.

Fix a row and count pairs with all rows, including itself, for which the projected difference is $t$. Counting by columns gives $C_t$ because each column and the fixed row have the same multiplicity distribution. Counting by row pairs gives $s(n-1)$ for $t\not\equiv0\pmod q$, and $n+(p+s)(n-1)=n^2-s(q-1)(n-1)$ for $t\equiv0\pmod q$. Thus we obtain relations \eqref{eq:sum}--\eqref{eq:ct}.
\end{proof}

Lemma 3.1 of \cite{BCNS} gives the three-phase Gram matrix and common row and column sums for $p\equiv2\pmod3$, $2\le s<p$ and phase $3p$. The proof of its Proposition 3.2 further gives the common multiplicity equations and equality of row and column multiplicities. The present lemma gives the corresponding Gram matrix and all autocorrelation equations for general one-sided prime-power phases.

\subsection{Multiplicities and block intersections}\label{sec:reduced}\label{sec:joint}\label{sec:joint-count}\label{ext:2:s2}

\begin{definition}\label{def:reduced}
In a cyclic additive group $G$ of order $q^b$, let $K$ be its subgroup of order $q$. For the nonnegative integer multiplicity vector $w=(w_t)_{t\in G}$, subtract the minimum multiplicity within each $K$-coset from every entry in that coset. The resulting vector is called the reduced multiplicity vector of $w$. For any multiplicity vector $v$, define its cyclic autocorrelation by
\[
C_t=\sum_{x\in G}v_xv_{x+t}\qquad(t\in G).
\]
The autocorrelation above refers only to operations on the group indices of the multiplicity vector.
\end{definition}

\begin{lemma}\label{r16:reduced}
Retain the normalization of Lemma \ref{r16:triangle} and suppose $q\ge 5$. Write $G=\mathbb Z_{q^b}$ and let $K$ be the subgroup of order $q$ of $G$. Subtract from the exponent multiplicities of each row and column, within each coset of $K$, the minimum multiplicity on that coset; this gives the same nonnegative integer vector $v$. Translate so that $v_0=M=\max_t v_t$, and write $\sum_t v_t=n-\ell q$, $C=s(n-1)$, $D=R+C$, $C_t=\sum_x v_x v_{x+t}$ and $B=\sum_{t\ne 0} v_t^2$. Then $C_t\le C$ for all $t\in G\setminus\{0\}$; if $t\in K\setminus\{0\}$, we have $C_0-C_t=R$, and $C_t$ is constant on every other coset of $K$. Moreover,
\[
 M>p,\quad M^2\le D,\quad 0\le\ell\le s-1,
 \quad B\le\frac C M(n-M)<s^2\left(1+\frac{sq}{p}\right)q,
\]
\[
 R\le M^2+\left\lfloor\frac{C}{M}\right\rfloor(n-M),
\]
\begin{equation}\label{nine-eq:block}
\left(n-M-\left\lfloor\frac{n-M}{q}\right\rfloor\right) M(M-1)\le s(s+1)(n-1)(n-2).
\end{equation}
\end{lemma}
\begin{proof}
By the cyclotomic polynomial $\Phi_{q^b}(X)=\sum_{i=0}^{q-1}X^{i q^{b-1}}$, if two multiplicity polynomials have equal values at $\zeta_{q^b}$, their difference is $\Phi_{q^b}(X)T(X)$. Since both degrees are less than $q^b$, $\deg T<q^{b-1}$ holds, so the difference coefficients are constant on each coset of $K$. Subtracting the minimum multiplicity within each coset gives the same reduced vector $v$ for all rows and columns. Row and column sums are unchanged, since the roots corresponding to a full $q$-cycle sum to zero.

Fix a row and count positions among its differences with all rows where the exponent difference equals $t$. If $t\ne 0$, each pair of distinct rows contributes at most once in each of the corresponding $s$ $Q$ blocks, for a total of at most $s(n-1)$. On the other hand, the actual multiplicities of the fixed row and each column are pointwise at least $v$, so at least $\sum_x v_x v_{x+t}=C_t$ positions have difference $t$. By $\sum_t C_t\zeta_{q^b}^t=\alpha\bar\alpha=R$, $\sum_t C_t X^t-R$ is divisible by $\Phi_{q^b}(X)$. Comparing coefficient differences on the same $K$ coset gives $C_0-C_t=R$ when $t\in K\setminus\{0\}$, with $C_t$ constant on the remaining $K$ cosets; also $C_0\le R+C=D=n^2-s(q-1)(n-1)$.

From $R\le C_0\le M\sum_t v_t\le M n$ we obtain $M>p$. Together with $M^2\le C_0\le D$ and $\sum_t v_t=n-\ell q\ge M>p$, this gives $0\le\ell\le s-1$. For any $t\ne 0$ we have $M(v_t+v_{-t})\le C$, and hence
\[
 B\le\left\lfloor\frac{C}{M}\right\rfloor\sum_{t\ne 0}v_t
 \le\frac{C}{M}(n-M)<s^2\left(1+\frac{sq}{p}\right)q.
\]
The stated norm bound now follows from $R\le M^2+B$.

Multiply the entire matrix by the same root of unity so that the maximum reduced multiplicity corresponds to zero, leaving row and column differences unchanged. Fix row $i$, use point set $X=\{c:y_{ic}\ne0\}$, and define a block $B_j=\{c\in X:y_{jc}=0\}$ for each $j\ne i$. At most $M+\lfloor(n-M)/q\rfloor$ entries of this row take the zero $y$ value, so the point set contains at least $n-M-\lfloor(n-M)/q\rfloor$ elements. Each column has actual zero multiplicity at least $M$, while the fixed row is nonzero there; each point thus belongs to at least $M$ blocks. At a common point of any two blocks, the $p$ component differences of the two rows relative to the fixed row belong to their respective $s$ $Q$ labels, so the $p$ component difference between the two rows takes at most $s^2$ values. Differences on $P$ are distinct, and the zero $y$ difference occurs at most once on $Q$; the block intersection size is therefore at most $s^2+s$. If point $j$ has block multiplicity $d_j$, then $d_j\ge M$. Counting points and ordered pairs of distinct blocks containing each point yields $\sum_j d_j(d_j-1)\le s(s+1)(n-1)(n-2)$. Substituting the lower bound for the number of points gives \eqref{nine-eq:block}.
\end{proof}

\begin{lemma}\label{r16:support}
Retain the hypotheses of Lemma \ref{r16:reduced}. If $b=1$, then $G=K$. If $b\ge 2$, suppose further that $n/M<q$, and for each prime divisor $l$ of $R$ for which $l$ has odd multiplicative order modulo $q$, assume $l^{q-1}\not\equiv 1\pmod{q^2}$. Then the support of $v$ is wholly contained in a single $K$ coset. In particular, $M>p$ shows that inequality $p(q-1)\ge sq$ suffices for $n/M<q$.
\end{lemma}
\begin{proof}
First, $q\nmid R$ holds. For a prime divisor $l$ with even multiplicative order modulo $q$, its decomposition group contains complex conjugation. The valuation of the ideal $(\alpha)$ at each prime above $l$ is thus $v_l(R)/2$. If the order is odd, condition $l^{q-1}\not\equiv 1\pmod{q^2}$ together with successive lifting gives $\ord_{q^b}(l)=q^{b-1}\ord_q(l)$, so its decomposition group contains the principal unit group $U=\{u\in\mathbb Z_{q^b}^\times:u\equiv1\pmod q\}$. Consequently $U$ fixes the ideal $(\alpha)$. The decomposition groups and root-of-unity adjustments here are related to the field descent method of \cite{SchmidtDescent}.

Take a generator $u$ of $U$ and denote its corresponding Galois automorphism by $\sigma$. Equality of principal ideals makes $\sigma(\alpha)/\alpha$ an algebraic integer unit. By $\alpha\bar\alpha=R$ all its conjugates have absolute value 1. By Kronecker's theorem \cite{Washington}, the unit must be a root of unity $\pm\zeta_{q^b}^t$ in $\mathbb Q(\zeta_{q^b})$. Modulo the prime ideal $(1-\zeta_{q^b})$, both $\sigma(\alpha)$ and $\alpha$ map to $n\not\equiv 0\pmod{q}$, so their ratio reduces to 1. Since $q$ is an odd prime, the sign must be positive.

By uniqueness of the reduced multiplicity vector, $v$ is invariant under the affine permutation $x\mapsto ux-t$. This permutation belongs to the semidirect product of the translation group of $G$ with $U$; its order is a power of $q$. The number of positions of maximum multiplicity is at most $n/M<q$, so at least one is a fixed point. Translate this point to zero; the permutation becomes multiplication by $u$.

Take any $x=q^j z\notin K$ with $q\nmid z$ and $j\le b-2$. For every $k$, select $m\in U$ such that $mx=x+k q^{b-1}$; equivalently solve congruence $(m-1)z\equiv k q^{b-1-j}\pmod{q^{b-j}}$. Thus each orbit outside $K$ contains its entire $K$ coset. Since each coset has at least one position of zero reduced multiplicity, there is no positive support outside $K$.
\end{proof}

Let $n=p+sq$, $2\le s<p$, with $p,q$ distinct odd primes and $q\ge 5$. Write matrix entries as $\zeta_{p^a}^{x_{ij}}\zeta_{q^b}^{y_{ij}}$ and let $K\le \mathbb Z_{q^b}$ be the subgroup of order $q$. Use the $P,Q_j$ block decomposition in Section~\ref{sec:cycle}.

\begin{lemma}\label{r16:vector}
Suppose the row and column constants satisfy \eqref{eq:triangle-relation}. Define
\[
 E(y)=\varphi(q^b)^{-1/2}\big(\zeta_{q^b}^{uy}\big)_{u\in \mathbb Z_{q^b}^\times}.
\]
Use the real part of the Hermitian inner product as the inner product. The vector sum of each row and column is the same vector $U$, with $\|U\|^2=R$. Group the positions of each ordered pair of distinct rows (columns) by their $x$ difference. A group has size $L=qd+e$, where $d$ is the number of $Q$ blocks in the group and $e\in\{0,1\}$ indicates whether it contains a position of $P$. Let $F$ be the sum of the vectors of the second row (column) in the group. Then
\begin{equation}\label{eq:unified-R3-4}
\sum_{\text{all ordered pairs and their groups in both directions}}(\|F\|^2-L-(L-1)e)=0.
\end{equation}
Moreover,
\[
\sqrt R\le p+s\max_{0\le x\le1}(\sqrt{q+(q+1)x}-x).
\]
\end{lemma}
\begin{proof}
Take the real part of the Hermitian inner product. By $\sum_{u\in \mathbb Z_{q^b}^\times}\zeta_{q^b}^{u d}=\sum_{u\in C_{q^b}}\zeta_{q^b}^{ud}-\sum_{v\in C_{q^{b-1}}}\zeta_{q^{b-1}}^{vd}$, the inner product is 1 for equal vectors, $-1/(q-1)$ for different vectors in the same $K$ coset, and zero otherwise. Each row and column has the same vector sum $U$ with $\|U\|^2=R$. Fix an ordered pair of distinct rows and group by $x$ difference. Group size is $L=qd+e$, where $d$ counts $Q$ blocks and $e=0,1$ indicates whether the group contains a position of $P$. Denote the sum of second-row vectors in this group by $F$. Define the analogous quantities for column pairs. Then
\[
 \sum_{\text{row pairs and their groups}}(\|F\|^2-L)=\sum_{\text{column pairs and their groups}}(L-1)e.
\]
Indeed, expanding the left-hand side gives inner products over ordered pairs of distinct columns in the same group. Fixing a column pair first, the same-group condition is invariant under transposition. Each second row can be paired with $L-1$ first rows, and the sum of the within-group inner products over rows equals $e$, since each primitive character sum on $Q$ vanishes.
Adding the two directions gives equation \eqref{eq:unified-R3-4}.
There is thus an ordered pair for which the sum over groups on the left is at most the corresponding sum on the right. Discard the singleton groups. Let $r$ denote the number of groups with $d>0$, and $h$ the number of these with $e=1$. Over the $r$ groups, the ordered pair selected by equation \eqref{eq:unified-R3-4} satisfies $\sum\|F\|^2\le sq+h+q\sum ed\le q(2s-r)+(q+1)h$; the vectors of the remaining $p-h$ singleton groups each have norm 1. The triangle and Cauchy--Schwarz inequalities give
\[
 \sqrt R\le p-h+\sqrt{r\{q(2s-r)+(q+1)h\}}
 \le p+s\max_{0\le x\le1}(\sqrt{q+(q+1)x}-x).
\]
The last step uses $r\le s$, $0\le h\le r$ and $r(2s-r)\le s^2$ and sets $x=h/s\in[0,1]$.
\end{proof}

Throughout the following argument, let $p,q$ be distinct odd primes, $a\ge1$, $1\le s<p$, $n=p+sq$, and the phase number be $p^aq$.

Use the exponent normalization of Lemma \ref{lem:projection} and write $A=(\zeta_q^{y_{ij}})$. Denote the common row and column sum by $\alpha$ and the multiplicity vector by $w$, and write $R=\alpha\bar\alpha=pn+sq$, $C=s(n-1)$, $D=R+C$ and $M=\max_i w_i$. By that lemma,
\begin{equation}
 \sum_iw_i=n,\quad \sum_iw_i^2=D,\quad
               \sum_iw_iw_{i+t}=C\ (t\ne0).                      \label{eq:unified-1}
\end{equation}
Translate the colors uniformly so that $w_0=M$; this preserves all row and column differences.

Fix two distinct rows and group columns according to their $x$ differences; call each group a label class. For a class, let $d$ count the $q$-cycles in it, and $e$ the positions from the $p$-cycle. By Lemma~\ref{lem:projection}, $e\in\{0,1\}$, and
\[
 L=qd+e,\qquad \#\{y\text{ differences equal to zero}\}=d+e .
\]
Denote by $f_t$ the number of entries of color $t$ in the second row within this class, and by $z_t$ the number of positions in which both rows have color $t$. Use analogous definitions for column pairs.

\begin{lemma}\label{BH-B-L2}
For each color $t$, sum over all ordered pairs of distinct rows and their label classes, and then over all ordered pairs of distinct columns and their label classes. This gives
\begin{equation}
        \sum_{\text{both directions}}\left[f_t(f_t-1)-(L-1)z_t\right]=0.       \label{eq:unified-2}
\end{equation}
\end{lemma}
\begin{proof}
Consider $i\ne j,c\ne b$ satisfying
\[
 x_{ic}-x_{jc}=x_{ib}-x_{jb},\qquad y_{jc}=y_{jb}=t.
\]
Fix $(i,j)$ first: each label class contributes $f_t(f_t-1)$. Fix $(c,b)$ first: the second row $j$ must have both entries equal to $t$ in this class of the column pair, and choose any other row $i$ in the class, giving contribution $(L-1)z_t$. Adding the transposed identity gives the result.
\end{proof}

For an ordered pair, set
\[
 V=\sum_{\text{classes}}\sum_t f_t(f_t-1),\qquad
 U=\sum_{\text{classes}}(d+e)(L-1).
\]
Summing \eqref{eq:unified-2} over the colors gives total $V-U$ equal to zero over all ordered pairs. Thus at least one pair of rows or columns satisfies $V\le U$. Fix such a pair. We retain the color information below and count $t=0$ and $t\ne0$ separately.

When $a>1$, the $x$-labels of some $q$-cycles may lie outside the coset of the $p$-cycle. All tests below allow $d>0,e=0$. Hence the same computation is valid for arbitrary $a$.

\begin{lemma}\label{r16:centered}
Use the notation of Lemma~\ref{BH-B-L2}. Let $r$ be the number of nonsingleton classes and $h$ the number of these with $e=1$; set $k=p-h$, let $g$ be the color multiplicity vector of singleton classes, and $E=0$ ($h=0$) or $E=s-r+h$ ($h>0$). Equation \eqref{eq:unified-R1-1} holds for every ordered pair.
\end{lemma}
\begin{proof}
For $v\in\mathbb R^q$ let $v^\circ=v-q^{-1}(\sum_i v_i)\mathbf1$. In one group,
\[
 \sum_i f_i(f_i-1)-(L-1)(d+e)
 =\|f^\circ\|^2-(q-1)(d+ed+e/q).
\]
The original expression for a singleton group is zero. In the remaining $r$ groups, the sum of $f$ is $w-g$, so the centered sum of squares is at least $\|(w-g)^\circ\|^2/r$. Also $\sum_{d>0}d=s$ and $\sum_{d>0}e=h$. If $h>0$, each of the remaining $r-h$ groups has $d\ge1$, so $\sum_{d>0}ed\le E$. Summing yields
\begin{equation}
 V-U\ \ge\ \frac{\|(w-g)^\circ\|^2}{r}-(q-1)(s+E+h/q). \label{eq:unified-R1-1}
\end{equation}

\end{proof}

Let $r$ be the number of classes with $d>0$, $h$ the number of these with $e=1$, and $k=p-h$ the number of singleton classes. Then $1\le r\le s$ and $0\le h\le r$. Let $b=s-r+1$ and $\ep=[h>0]$, and set
\[
 U_0=(b+\ep)(qb+\ep-1)+2q(h-\ep)+(q-1)(r-1-h+\ep),
 \qquad T=r(U_0+sq+h).
\]
We have $U\le U_0$. Indeed, the contribution of a class is $qd^2-d+(q+1)ed$. First put the $h$ marks on the largest $d$, then move all remaining surplus over $1$ to a largest entry. Neither operation decreases the sum.

\begin{lemma}\label{BH-B-L3}
Let $g_t$ be the total number of entries of color $t$ in the second row on singleton classes. There is at least one choice of $r,h$ satisfying
\begin{equation}
\begin{aligned}
 &\|w-g\|_2^2\le T,\qquad \sqrt D\le k+\sqrt T,\\
 &D-2kM+k\le T,\qquad
 M\le k+\frac{r+\sqrt{r^2+4rU_0}}2 .                           
\end{aligned}\label{eq:unified-3}
\end{equation}
If $M-k\ge\lfloor C/M\rfloor$, then also $D-2kM+k^2\le T$.
\end{lemma}
\begin{proof}
Fix the ordered pair selected above by double counting, transposing if necessary. Applying Cauchy's inequality to the multiplicities of each color among the $r$ nonsingleton classes gives
\[
 \sum_t(w_t-g_t)^2\le r\sum_{d>0}\sum_t f_t^2
      = r(V+sq+h)\le T.
\]
Use $\|g\|_2\le k$, $\|g\|_2^2\ge k$ and $w\cdot g\le kM$ for the first three inequalities. Put $F=M-g_0$; then $V\ge F^2/r-F$, and solving the quadratic inequality gives the fourth. By \eqref{eq:unified-1}, $w_t\le C/M$ when $t\ne0$. Under the additional condition, subtracting $k$ units from $w$ minimizes the squared norm of the remainder by subtracting all of them from the maximal entry, since it remains at least as large as every other entry at each step. Thus the final bound holds.
\end{proof}

Furthermore, $D\le nM$ and $M^2\le D$. By \eqref{eq:unified-1} we obtain $M(w_t+w_{-t})\le C$, so
\begin{equation}
 n-M\le\tfrac{q-1}2\lfloor C/M\rfloor,\quad
 \tfrac{(n-M)^2}{q-1}\le D-M^2\le(n-M)\lfloor C/M\rfloor.       \label{eq:unified-4}
\end{equation}

Suppose $2\le s<p$ and $n=p+sq$. Use the preceding normalization and $w,M,R,C,D$, with $K\le C_{p^a}$ the subgroup of order $p$. From $(n-M)^2\le(q-1)(D-M^2)$ and $qD-n^2=(q-1)R$ we have
\[
 M\le\frac{n+(q-1)\sqrt R}{q}.
\]

\subsection{Determinant norms and congruences}\label{sec:joint-screen}\label{sec:joint-enum}\label{sec:detnew}

\begin{proposition}\label{thm:det}

Let $p,q$ be distinct odd primes, $a\ge1$, $1\le s<p$ and $n=p+sq$. If $n$ is even and $\BH(n,p^aq)$ exists, then for each prime $\ell$ satisfying $\ell\ne q$ and $-1\in\langle\ell\bmod q\rangle$, $v_\ell(s)$ is even.

\end{proposition}
\begin{proof}
Suppose the indicated matrix exists. Take $A$ from Lemma \ref{lem:projection} and let $K=\mathbb Q(\zeta_q)$ and $\beta=\det(A)/\alpha\in K^\times$. By \eqref{eq:gram}, $\alpha\bar\alpha=sq+pn$; the eigenvalues of $J$ are $n$ (once) and zero ($n-1$ times), so
\[\beta\bar\beta=(sq)^{n-1}.\]
As $\ell\ne q$, the prime $\ell$ is unramified in $K$. The decomposition group of any prime ideal $\mathfrak p$ above $\ell$ is generated by $\ell\bmod q$, hence contains complex conjugation \cite{Washington}, i.e., $\bar{\mathfrak p}=\mathfrak p$. Taking normalized discrete valuations in the above equation gives
\[
2v_{\mathfrak p}(\beta)=(n-1)v_\ell(s).
\]

The left side is even and $n-1$ is odd, so $v_\ell(s)$ is even. Here only integrality of prime ideal valuations of nonzero field elements is needed; there is no need first to prove integrality of $\beta$.
\end{proof}

Similarly, for odd order $n$, if $\BH(n,pq)$ exists, then for every prime $\ell$ satisfying $\ell\nmid pq$ and $-1\in\langle\ell\bmod pq\rangle$, from

\[\det(H)\overline{\det(H)}=n^n\]

we find that $v_\ell(n)$ is even. This is the classical self-conjugacy determinant condition \cite{deLauney,Brock,Washington,Winterhof} and is not a new theorem. Proposition \ref{thm:det} is an application of the traditional valuation method to the specified phase projection.

In the case of one-sided prime-power phase $p^aq$, we use the normalization and common multiplicities of Section \ref{sec:joint}.

First use the determinant and norm conditions.
Let $\ell$ be a prime. If $\ell\nmid m$ and some power $\ell^j\equiv-1\bmod m$, then in $\mathbb Q(\zeta_m)$ each prime ideal above $\ell$ is fixed by complex conjugation. Indeed its decomposition group is generated by Frobenius $\ell$. Since $\ell$ is unramified, if $\beta\bar\beta$ is rational then its $\ell$-adic valuation is even. The following tests are used only for primes satisfying these conditions.
\begin{itemize}[leftmargin=2em,itemsep=2pt,topsep=1pt]
\item Determinant of the original matrix: when $n$ is odd, use $|\det H|^2=n^n$ \cite{Brock,Winterhof}. If $\ell$ occurs in $n$ to an odd power, and a power of it modulo $pq$ is $-1$, a contradiction follows. Raising further to the $p^{a-1}$-th power lifts to modulo $p^a q$ because $p$ is odd.
\item Determinant of the projection: if $n$ is even, $|\det A/\alpha|^2=(sq)^{n-1}$. If $\ell\ne q$ occurs to an odd power in $s$ and $\ord_q(\ell)$ is even, this yields a contradiction.
\item Norm of the common row and column sum: similarly check $\alpha\bar\alpha=R$. Since $R\equiv p^2\bmod q$, $q\nmid R$.
\end{itemize}

Next test the multiplicity inequalities.
Enumerate $r,h$, testing the square-root bound in \eqref{eq:unified-3} and all conditions \eqref{eq:unified-3} and \eqref{eq:unified-4} for the integer $\lceil D/n\rceil\le M\le\lfloor\sqrt D\rfloor$. If there is no admissible $M$, the parameter is excluded.

Finally, test the multiplicities on multiplicative orbits.
In $\F_q^*$ take the subgroup $P$ of order
\[
 d_0=\gcd\bigl(\{q-1\}\cup
 \{\ord_q(\ell):\ell\mid R,\ \ord_q(\ell)\text{ is odd}\}\bigr).
\]
For even order, every prime ideal above $\ell$ has exponent $v_\ell(R)/2$ in $(\alpha)$. For odd order, $P$ lies in each corresponding decomposition group. Thus $P$ fixes $(\alpha)$. Let $g$ generate $P$, with $\sigma_g(\zeta_q)=\zeta_q^g$. Every conjugate of the unit $\sigma_g(\alpha)/\alpha$ has absolute value $1$, so by Kronecker's theorem it is a root of unity of the form $\pm\zeta_q^t$. Modulo $1-\zeta_q$, $\alpha\equiv n\ne0$; hence only the positive sign is possible.

Compare the coefficients of $\sigma_g(\alpha)=\zeta_q^t\alpha$. Since both coefficient sums agree, $w$ is invariant under $i\mapsto gi-t$. If $d_0>1$, translate its unique fixed point to $0$; allow $w_0$ to range from $0$ to $M$. If $d_0=1$, we may put $w_0=M$. Each of the remaining $(q-1)/d_0$ orbits has one multiplicity taking values from $0$ to $M$; for $w_0=M$ use also the upper bound $\lfloor C/M\rfloor$.

In enumeration, the initial required sum and sum of squares of the undetermined orbit values are respectively $(n-w_0)/d_0,(D-w_0^2)/d_0$, which must be integers. If $j$ terms remain, let the required sum and sum of squares be $z,b$ and the upper bound $c$. By nonnegativity and Cauchy--Schwarz necessarily
\[
 0\le z\le b\le\min(cz,z^2),\qquad z^2\le jb,\quad b\equiv z\bmod 2.
\]
Substitute the entries one at a time, subtracting the corresponding values and squares. At the end, check the maximum and every nonzero shift in \eqref{eq:unified-1}. If there is no admissible multiplicity vector, the parameter is excluded. If there are solutions in the range of Lemma A.1 of the supplementary material \cite{Supplement}, verify $M$ and the number of positive entries for every solution, then apply the weighted inequality (28) there. For comparison with the original verification logs, the original determinant, projection determinant, common row and column sum norm, multiplicity inequality, orbit multiplicities and weighted inequality are denoted B, G, R, I, W and J, respectively.

We retain the normalization in Lemma \ref{lem:projection} and the notation $w$ and $A,\alpha,R,C,D$ in \eqref{eq:unified-1}.

Let $F=\Q(\zeta_q)$ and $K=\Q(\zeta_{p^a},\zeta_q)$. Over the ring of integers set $\zeta_{p^a}\mapsto1$ to obtain
\[
 \rho:\mathcal O_K\longrightarrow S=\F_p[X]/(\Phi_q),\qquad
 \rho(\zeta_q)=X,\quad \rho(\det H)=\rho(\det A).
\]
Since $p\ne q$, $S$ is a direct product of finite fields; division below is only by units.

\begin{lemma}\label{lem:detres}
Retain all the hypotheses and notation of this section for the one-sided prime-power phase $p^aq$. If every prime $\ell$ dividing $ns$ other than $q$ has even order modulo $q$, let $r$ be the number of distinct prime factors of $n$. Then
\begin{equation}\label{eq:detres}
 \rho(\alpha)^{2^r}\in\F_p^\times\langle X\rangle.
\end{equation}
Equivalently, after reducing $(\sum_iw_iX^i)^{2^r}$ modulo $(p,X^q-1)$, at least $q-1$ of its $q$ coefficients coincide.
\end{lemma}
\begin{proof}
Write $d=\det H,\ \beta=\det A/\alpha$. Since $A\mathbf1=\alpha\mathbf1$, the monic characteristic polynomial of $A$ is divisible in $\mathcal O_F[T]$ by $T-\alpha$, and the quotient has constant term $(-1)^{n-1}\beta$, hence $\beta\in\mathcal O_F$. Taking the Gram determinant gives $d\bar d=n^n$ and $\beta\bar\beta=(sq)^{n-1}$. Also $p\nmid nsq$ and $\alpha\bar\alpha=R\equiv sq\pmod p$, so the images of $d,\beta,\alpha$ in $S$ are units. Since $q$ is totally ramified and every prime ideal above each other prime factor of $s$ is fixed by conjugation, $\bar\beta/\beta$ is a unit, all of whose conjugates have modulus 1, hence a root of unity.

For each $\ell\mid n$ choose a power $\tau_\ell$ of its Frobenius automorphism restricting to complex conjugation on $F$. Since $K/\Q$ is Abelian, $\tau_\ell$ fixes each prime ideal over $\ell$. Define the multiplicative operator $\Delta_\tau(z)=\tau(z)/z$. Apply each $\Delta_{\tau_\ell}$ successively to $d$. Since $d\bar d=n^n$, $(d)$ contains only prime ideals over prime factors of $n$. Each $\Delta_{\tau_\ell}$ removes valuations over $\ell$ without introducing valuations above other rational primes; the operators commute because the Galois group is Abelian. The resulting unit has conjugates all of absolute value one and is therefore a root of unity. Its image belongs to $\{\pm X^j\}$. Each $\tau_\ell$ induces $X\mapsto X^{-1}$ on $S$; consequently
\[
 \rho((\overline{\det A}/\det A)^{(-2)^{r-1}})\in\{\pm X^j\}.
\]
Eliminate $\bar\beta/\beta$ and use $\alpha\bar\alpha=R$ to obtain \eqref{eq:detres}. Reduce the left-hand side modulo $X^q-1$ to its representative $f(X)$ of degree less than $q$. Since $\Phi_q=1+X+\cdots+X^{q-1}$, $f(X)\equiv cX^j\pmod{\Phi_q}$ ($c\in\F_p^\times$) holds if and only if all coefficients except the $j$th are equal and the difference between the $j$th coefficient and the others is $c$. If all coefficients are equal, the image of $f$ in $S$ is zero, contradicting the invertibility of $\rho(\alpha)$. Thus \eqref{eq:detres} is equivalent to at least $q-1$ coefficients being equal.
\end{proof}

\begin{lemma}\label{lem:modpsq}
Let $p\ge5$ be primes, $\gcd(n,3p)=1$, $H=(\zeta_{p^a}^{x_{ij}}\omega^{y_{ij}})\in\BH(n,3p^a)$, $\omega=\zeta_3$ and $A=(\omega^{y_{ij}})$. If every prime factor of $\ell\mid n$ satisfies $\ell^{p-1}\not\equiv1\pmod{p^2}$, put $F=\Q(\omega)$ and $K_0=F(\zeta_p)$. By row scaling one can make $d=\det H\in K_0$, and
\[
 N_{K_0/F}(d)\equiv(\det A)^{p-1}\pmod{p^2\Z[\omega]}.
\]
If every $\ell\mid n$ additionally satisfies $\ell\equiv2\pmod3$, then $(\det A)^{6(p-1)}$ is congruent to a rational integer modulo $p^2$.
\end{lemma}
\begin{proof}
\textbf{Step 1: Normalization and differentiation of the determinant.} Let $\zeta=\zeta_{p^a},\eta=\zeta_p,t=\eta-1,h=p^{a-1},K=F(\zeta)$. Since $p\nmid n$, choose an integer $r$ such that $nr\equiv-\sum_{ij}x_{ij}\pmod{p^a}$; multiplying one row by $\zeta^r$ leaves $A$ unchanged and gives $\sum_{ij}x_{ij}\equiv0\pmod{p^a}$. With nonnegative integer representatives, put $D(X)=\det(X^{x_{ij}}\omega^{y_{ij}})$. By $H^{-1}=H^*/n$ and the formula for differentiation of a determinant, $n\zeta D'(\zeta)=d\sum_{ij}x_{ij}$, so $D'(\zeta)\in p^a\mathcal O_K$.

\textbf{Step 2: The determinant belongs to the lower cyclotomic field.} When $a>1$, $v_p(\ell^{(p-1)p^i}-1)=i+1$ shows that the generator of $\operatorname{Gal}(K/K_0)$ defined by $\sigma(\zeta)=\zeta^{1+p}$ and $\sigma|_F=1$ fixes each prime ideal above $\ell\mid n$. Thus $\sigma(d)/d$ is an algebraic integer unit. By $d\bar d=n^n$ its conjugates have modulus 1, so it is a root of unity. Write $\sigma(d)/d=\epsilon\zeta^u$ with $\epsilon^6=1$. Its relative norm for $K/K_0$ is 1, hence
\[
 \epsilon^h\zeta^{u\sum_{i=0}^{h-1}(1+p)^i}=1.
\]
Since $\gcd(h,6)=1$ and $v_p(\sum_{i=0}^{h-1}(1+p)^i)=a-1$, we have $\epsilon=1$ and $p\mid u$. Choose $0\le j<h$ with $pj\equiv u\pmod{p^a}$; then $\zeta^{-j}d$ is fixed by $\sigma$. It is also an algebraic integer, so by $\mathcal O_{K_0}=\mathbb Z[\omega,\eta]$ we may write $d=\zeta^jf(\eta)$, $0\le j<h$, $f\in\Z[\omega][X]$ and $\deg f\le p-2$. For $a=1$, simply take $j=0$. Thus
\[
 D(X)=X^jf(X^h)+\Phi_{p^a}(X)E(X),\qquad E\in\Z[\omega][X].
\]
Differentiate and multiply by $\zeta$; using $\zeta\Phi'_{p^a}(\zeta)=p^a/t$ gives
\[
 jd+h\zeta^j\eta f'(\eta)+(p^a/t)E(\zeta)\in p^a\mathcal O_K.
\]
The latter two terms belong to $h\mathcal O_K$ (since $p/t$ is an algebraic integer). Because $d\bar d=n^n$ and $p\nmid n$, $d$ is a unit at every prime ideal above $p$, so $h\mid j$. By $0\le j<h$, $j=0$, that is, $d\in K_0$.

\textbf{Step 3: Relative norm modulo $p^2$.} Dividing by $h$ gives $E(\zeta)\equiv-\eta t f'(\eta)/p\pmod{t\mathcal O_K}$. The right-hand side is an algebraic integer, so $f'(\eta)\in t^{p-2}\mathcal O_{K_0}$. Write $f(1+T)=\sum_{i=0}^{p-2}c_iT^i$. At every prime above $p$, normalize the valuation of $t$ to 1; the valuations of the nonzero terms $ic_it^{i-1}$ are pairwise distinct modulo $p-1$. Hence $c_i$ ($i\ge1$) has valuation at least 1 at each prime ideal of $F$ above $p$. As $p$ is unramified in $F$, $c_i\in p\mathbb Z[\omega]$. Thus $E(\zeta)\equiv0\pmod t$; reducing modulo $\zeta-1$, use $\mathbb Z[\omega,\zeta]/(1-\zeta)\cong\mathbb Z[\omega]/p\mathbb Z[\omega]$ to obtain $E(1)\in p\mathbb Z[\omega]$. Therefore
\[
 d\equiv f(1)\equiv f(1)+pE(1)=D(1)=\det A\pmod{t^p\mathcal O_{K_0}}.
\]
Each Galois automorphism fixing $F$ preserves the ideal $(t^p)$, so the product congruence for the relative norm still holds in this ideal. The prime $p$ is unramified in $F$; at every prime ideal of $K_0/F$ over $p$, $t$ has valuation one and $p$ has valuation $p-1$. Therefore $(t^p)\cap\mathcal O_F=p^2\mathcal O_F$, yielding the first equation. If every $\ell\mid n$ is congruent to two modulo three, it is inert in $F$. By $N(d)\overline{N(d)}=n^{n(p-1)}$, $N(d)$ equals $n^{n(p-1)/2}$ times a sixth root of unity; taking sixth powers gives the result.
\end{proof}

\subsection{Upper bounds on parameters}\label{ext:1:s1}\label{ext:1:s2}

For $p>q\ge5$, $1\le s<p$ and $a,b\ge1$, Theorem 4.6 of supplement \cite{Supplement} already gives finite bounds
\[
 q<3s^2+5s+6,\qquad p<2s^3+10s^2+8s+1;
\]
If $q\ge4s+10$, then $p<2(3s^2+3s+1)$. We establish stronger bounds below. The case $s=1$ in Theorem \ref{thm:q5linear} and Proposition \ref{ext:4:t2} is excluded directly by Theorem \ref{thm:sumall}, proved independently in Section \ref{sec:sum} without relying on these bounds.

\begin{theorem}\label{ext:2:t3}
Let $p>q\ge5$ be primes, $2\le s<p$ and $a,b\ge1$. If $\BH(p+sq,p^a q^b)$ exists, then
\[
 p\le\max\{\min(s^2+2s,2sq),B(s,q)\},\quad
 B(s,q)=
 \begin{cases}
 (49s-45)/3,&q=5,\\
 2s-1+4(s-1)/(\sqrt{2q+1}-3),&q\ge7 .
 \end{cases}
\]
In particular, if the row and column constants both satisfy \eqref{eq:triangle-relation}, then $p\le B(s,q)$.
\end{theorem}
\begin{proof}
If \eqref{eq:triangle-relation} fails, Lemma \ref{r16:triangle} gives $p\le\min(s^2+2s,2sq)$. If it holds, Lemma \ref{r16:vector} gives $\sqrt R\le p+sc$, where $c=7/3$ ($q=5$) or $c=\sqrt{2q+1}-1$ ($q\ge7$). Squaring (equivalently $p(q-2c)\le sc^2-q$, with $c$ the indicated maximum) gives $p\le B(s,q)$, proving Theorem~\ref{ext:2:t3}.
\end{proof}

\begin{corollary}\label{ext:1:t2}
Let $p,q$ be distinct odd primes, $2\le s<p$ and $a\ge1$. If $\BH(p+sq,p^a q)$ exists, then
\[
 {\ \begin{aligned}
 q\ge7&\ \Longrightarrow\quad p\le 2s-1+\frac{4(s-1)}{\sqrt{2q+1}-3},\\
 q=5&\ \Longrightarrow\quad 3p\le49s-45 .
 \end{aligned}\ }
\]
In particular, when $p>q\ge5$, both $p,q$ admit linear upper bounds in $s$.
\end{corollary}
\begin{proof}
By Lemma \ref{r16:triangle}, \eqref{eq:triangle-relation} holds when $b=1$. The case where \eqref{eq:triangle-relation} holds in the proof of Theorem \ref{ext:2:t3} uses only Lemma \ref{r16:vector}, without requiring $p>q$, giving the two stated inequalities.
\end{proof}

\begin{lemma}\label{BH-B-L4}
Let $p>q$ be distinct odd primes, $a\ge1$, $2\le s<p$, and suppose $\BH(p+sq,p^aq)$ exists. Retain the quantity $T=r(U_0+sq+h)$ of this section, regarding it as a function of $q,s,r,h$, and define
\[
                   A_s=\max_{1\le r\le s,\ 0\le h\le r}T(1,s,r,h),
\]
where $T(1,s,r,h)$ denotes substitution of $q=1$ into this algebraic expression. Then $q<4A_s/s$ and $p<s^2q$.
\end{lemma}
\begin{proof}
For fixed $r$, increasing $h$ does not decrease $T$. When $h=r$, $U_0=q\{(s-r+1)(s-r+2)+2(r-1)\}$, so $T(q,s,r,h)\le T(q,s,r,r)\le qT(1,s,r,r)\le qA_s$. Also
\[
 D=p^2+spq+sp+s(s+1)q-s>p^2+spq .
\]
By \eqref{eq:unified-3}, we have $\sqrt D\le p+\sqrt{qA_s}$. Squaring and eliminating $p^2$, then using $p>q$, gives
\[
                 sq<2\sqrt{qA_s}+A_s.
\]
When $q=4A_s/s$, the right-hand side equals $(1+4/\sqrt s)A_s<4A_s$, and the right-hand side divided by $q$ decreases with $q$, a contradiction.

From $D=n(p+s)+s(q-1)$ we get $M>p+s$. Let $p\ge s^2q$; then $C/M<s+1$. Using \eqref{eq:unified-4} gives $k'=n-M\le s(q-1)/2$. On the other hand,
\[
 s(q-1)(n-1)=n^2-D\le 2nk'-(k')^2-k'.
\]
If $k'=0$ there is a contradiction. If $k'\ge1$, the right-hand side is at most $2(n-1)k'$, with equality requiring $k'=1$. As $s(q-1)\ge4$, this is impossible.
\end{proof}

For $s=2,6,7,8$ we compute $A_s$ directly below. Increasing $h$ does not decrease $T$, so only $h=r$ is needed. Put $t=s-r$; from the expression for $U_0$ we obtain
\[
T(1,s,r,r)=(s-t)(t^2+4s),\qquad
4s^2-T(1,s,r,r)=t\{4s-(s-t)t\}\ge0,
\]
since $(s-t)t\le s^2/4\le4s$. Equality is attained by $t=0$, so $A_s=4s^2$ and the corresponding values of $4A_s/s$ are $32,96,112,128$, respectively.

\begin{theorem}\label{thm:q5linear}
Let $p>5$ be a prime, $1\le s<p$ and $a,b\ge1$. If $\BH(p+5s,p^a5^b)$ exists, then
\[
 p\le\max\{6s,19s/3-6\}.
\]
\end{theorem}
\begin{proof}
When $s=1$, Theorem \ref{thm:sumall} excludes the case directly. Henceforth $s\ge2$; suppose that $p$ exceeds the right-hand side. If the $P$ sets on the three edges have no common position, each intersection of two $P$ sets contains at most one point in each $Q$ of the third edge, since its $y$ difference is fixed. Thus $3p\le n+3s$, contradicting $p>4s$. Likewise for columns, so we may normalize the $y$ differences on $P$ to zero.

Write $\Gamma=C_{5^b}$ and let $K_5$ be its subgroup of order 5. By the coefficient relations for the common row and column sum $\alpha$ and $\Phi_{5^b}$, subtracting the minimum multiplicity in each $K_5$ coset of any row or column gives the same reduced vector $v$. Translate a largest entry to zero, and write $v_0=m$, $E=\sum_{i\notin K_5}v_i$ and $C_u=\sum_iv_iv_{i+u}$. Autocorrelation counting gives $C_u\le s(n-1)$ ($u\ne0$), and $C_u$ is constant on each external coset. From $\alpha\bar\alpha=R=p^2+5s(p+1)$ we obtain $C_0-C_u=R$ ($u\in K_5\setminus\{0\}$). Hence $mn\ge C_0\ge R>pn$, $m>p$, and $mv_u\le C_u$ ($u\ne0$). Therefore
\[
 R\le m^2+s(n-1)(n-m)/m.
\]
The right-hand side is increasing for $m\ge p$ (its derivative is at least $2p-sn^2/p^2>0$); at $p+7s/4$ its value is at most $p^2+7ps/2+(49/16+143/31)s^2<R$. Thus $m>p+7s/4$.

For $i\in K_5$ put $w_i=v_i+(n-\sum_{j\in K_5}v_j)/5$, which equals the actual multiplicity plus one fifth of the number of external entries in the row or column. For an external coset $A_0$ write $r_{A_0}=\sum_{i\in A_0}v_i$ and set
\[
 B=\sum_{A_0\ne K_5}\sum_{i\in A_0}(v_i-r_{A_0}/5)^2,\quad
 T=3s-w_0+p,\quad t=T/s,\quad h=E/(5s).
\]
Average over all primitive characters $y\mapsto\zeta_{5^b}^{uy}$ ($u\in\Z_{5^b}^{\times}$). Distinct entries in the same coset have average inner product $-1/4$; entries in different cosets have inner product zero. Therefore
\begin{equation}\label{eq:q5mean}
 \sum_{i\in K_5} w_i^2+B=(n^2+4R)/5,\quad t<5/4,\quad
 \sum_{i\in K_5\setminus\{0\}}w_i=(2+t)s.
\end{equation}

Group by $x$ differences. Each group has length $L=5d+e$, with $d$ the number of $Q$ and $e\in\{0,1\}$. Suppose the second row has $z$ external entries in the group. Let $f_i$ be the original count in $K_5$ plus $z/5$, with $x'_i=f_i-d$; let $B'$ be the corresponding centered sum of squares of the external counts, and $\sum_i x'_i=e$. Average the rectangle identity of Lemma \ref{r16:vector} over all primitive characters and multiply by $4/5$. The following group quantity sums to zero over all ordered pairs in both row and column directions:
\[
 V=\sum_{i\in K_5}(x'_i)^2+B'-4(1+e)d-e.
\]
Indeed, the sum of $y$ phase differences in each group is $e$, so the group's contribution in the rectangle double count is $(L-1)e$. Expanding gives the displayed formula. Set $\delta=V-6f_0+16d+6e$. When $d\ge1$, for any $j\in K_5\setminus\{0\}$,
\begin{equation}\label{eq:q5delta}
 \delta\ge(6-4e)(d-1),\qquad \delta-2f_j+2d\ge(6-4e)(d-1).
\end{equation}
Each $x'_i$ has fractional part $r=\{z/5\}$, and every integer $k$ satisfies $(x'_i-k)(x'_i-k-1)\ge-r(1-r)$. Distributing the external counts evenly within cosets minimizes the sum of squares, yielding $B'\ge5r(1-r)$ (using $x(1-x)+y(1-y)\ge\{x+y\}(1-\{x+y\})$). Take $k=2$ at index zero and $k=-1$ at the other indices; summing gives $\sum_i(x'_i)^2+B'\ge6x'_0-e-6$. Replacing the $j$ term by $k=0$ adds $2x'_j$ to the right-hand side. Substitution proves equation \eqref{eq:q5delta}. Both left-hand sides are also nonnegative for singleton groups, since $6f_0+2f_j\le6$. The sum of $\delta$ over the groups of each pair has mean $6T-2s$. Hence
\begin{equation}\label{eq:q5t}
 t\ge1/3,\qquad hs\le w_j\le3T\quad(j\ne0,\ j\in K_5).
\end{equation}

Note that $t\ge1/3$ in \eqref{eq:q5t} uses only \eqref{eq:triangle-relation}, rectangle double counting, and the sums of squares of each group; it does not depend on the initial contradiction hypothesis or $m>p+7s/4$. Thus whenever $p>4s$ (when the preceding triangle count already ensures \eqref{eq:triangle-relation}), one may use $3(w_0-p)\le8s$ directly.

Let $N$ count positions in the group whose $y$ differences are not in $K_5$, and let $\delta'$ denote the value for the reverse ordered pair in the same group. Then $\delta+\delta'\ge4N/25$. When $N=0$ or $d\ge2$, this inequality follows from \eqref{eq:q5delta} and $N\le5d$. In the remaining case $d=1,N=5$, let $z$ be the number of external entries of the second row in the group and $j$ its zero-color multiplicity; set $u=L-z-j$, $r'=u\bmod4$ and $z'=z\bmod5$. Distributing multiplicities as evenly as possible among its four nonzero colors and within external cosets gives
\[
 \sum_i(x'_i)^2+B'\ge j^2+\frac{u^2+r'(4-r')}{4}
 -\frac{(L-z)^2}{5}+\frac e5+\frac{z'(5-z')}{5}.
\]
Substitute $\delta$ and minimize over $0\le j\le L-z$; taking $z=0,\ldots,L$ yields the lower bound on $5\delta$
\[
 e=0:(0,2,0,4,14,30),\quad e=1:(0,4,4,0,2,10,34).
\]
If $5(\delta+\delta')<4$, then for $e=0$ the two rows contain at most four external entries in total, contradicting $N=5$. For $e=1$, the numbers of external entries can only be $(3,3),(3,4),(4,3)$. External entries in each row must be concentrated in a single coset; otherwise the sum of squares increases by at least $2(z-1)/5$, increasing the corresponding $5\delta$ or $5\delta'$ by at least 4. Let $c\ne0$ be the difference of the first and second rows in quotient group $\Gamma/K_5$ on $Q$. Each row has at most four external entries, so among the five positions of $Q$ it has at least one zero quotient class; the rows cannot both have zero class at the same position. Where the first row has class zero, the second row's unique nonzero class is $-c$; similarly the first row's unique nonzero class is $c$. If two external entries meet, the difference is $2c$. Since the quotient group has odd order, $2c$ is neither zero nor $c$, and hence cannot occur on $P$ or $Q$. At $P$ the quotient classes of both rows must coincide, so both are zero. At least six external entries would have to occupy distinct positions among the five of $Q$, a contradiction. The detailed lower bound is in Theorem 4.9 of the supplementary material \cite{Supplement}.

Each column contains at least $m$ zeros and $E$ external entries, so at least $2mE$ ordered pairs of distinct rows have nonzero quotient-group difference in each column. Sum over the row direction and divide by $n(n-1)$ to obtain a mean $\sum N$ of at least $2mE/(n-1)$ per pair; the column direction is analogous. Averaging the estimate for reversed pairs yields $6T-2s\ge4mE/[25(n-1)]$. Since the four $w_j$ ($j\ne0$) are at least the common shift $w_0-m$ and sum to $(2+t)s$, we have $w_0-m\le(2+t)s/4$. For $t\le2/5$ this gives $m\ge p+(5/2-5t/4)s\ge p+2s$ and hence $m/n\ge8/11$. Substitution into $E=5sh$ gives $6(t-1/3)\ge(32/55)h$ and therefore $h\le11(t-1/3)$.

Choose one representative from each pair of nonzero quotient classes $A_0,-A_0$, writing $E_{A_0}=r_{A_0}+r_{-A_0}$, $W=\sum_{i\in K_5}v_i$ and $c_{A_0}$ for the constant value of $C_u$ on that class. Then $m(v_u+v_{-u})\le c_{A_0}$ and $5c_{A_0}=WE_{A_0}+D_{A_0}$, where $D_{A_0}$ is the weight sum of pairs with both ends external and difference in $A_0$. By pairing opposite classes, $\sum_{A_0}D_{A_0}\le E^2/2$. Since $W\ge m,\sum E_{A_0}^2\le E^2$,
\[
 B\le\sum_{A_0}(E_{A_0}c_{A_0}/m-E_{A_0}^2/10)
 \le (1/10+(W-m+E/2)/(5m))E^2 .
\]
From $W+E\le n$, $p>6s$ and $m>p+7s/4$ we obtain $W-m+E/2\le n-m<13s/4$ and $m>31s/4$, so the coefficient in parentheses is smaller than $1/10+13/155<1/5$. If $t\le2/5$, use $w_0=m+(n-W)/5$ and $E\le n-W$ to obtain $W-m+E/2\le n-w_0=(2+t)s\le12s/5$; also $m>8s$, so the coefficient is smaller than $1/10+3/50<1/6$.

Let $S_0=2+t,L_0=S_0-4h,k_0=3t-h$. By equation \eqref{eq:q5t}, the four $w_j/s\ge h$ satisfy $L_0\ge0$. Also $3k_0-L_0=8t+h-2>0$, hence $0\le L_0\le3k_0$. Choose $j=0,1,2$ such that $jk_0\le L_0\le(j+1)k_0$. The four $w_i/s$ ($i\ne0$) are in $[h,3t]$ and sum to $S_0$. Moving surplus to larger entries until an endpoint is reached maximizes their sum of squares, which is at most
\[
 P_j=j(3t)^2+(h+L_0-jk_0)^2+(3-j)h^2.
\]
On the other hand, \eqref{eq:q5mean} shows that this sum of squares plus $B/s^2$ equals $2(p/s)t+4/s-4+6t-t^2>18t-t^2-34/9$. The last step uses $p>6s$ for $s\le18$ and $p>19s/3-6$ together with $4-12t\le0$ for $s\ge18$. Thus $F_j=P_j+C_0h^2+t^2-18t+34/9$ must be positive. Add $0\le h\le S_0/4$ and the interval condition above for each $j$; since $F_j$ is convex, its maximum is attained at a polygon vertex. All vertices are obtained by intersecting pairs of boundary lines.
Use $C_0=25/6$ in $t\in[1/3,2/5]$, adding $h\le11(t-1/3)$, and $C_0=5$ in $t\in[2/5,5/4]$. Exact rational vertex verification gives nonpositive maxima for all three types of $j$ (the final table in the proof of Theorem 4.9 of the supplementary material \cite{Supplement} and \texttt{bounds.py}), a contradiction.
\end{proof}

\begin{proposition}\label{ext:4:t2}
Let $p>q\ge5$ be distinct primes, $a,b\ge1$ and $1\le s<p$. If $\BH(p+sq,p^a q^b)$ exists, then for each integer $3\le m\le3s$ define $k=\lceil 2m/3\rceil$,
\[
 F_s(m)=(s+1-\lceil k/2\rceil)(s+1-\lfloor k/2\rfloor)+\lfloor k/2\rfloor-1 .
\]
Let $h=\lfloor m/3\rfloor$, write $m=hv+w$ and $0\le w<h$, and put $D(m)=v^{h-w}(v+1)^w$.
Then
\begin{equation}
 {p\le\max\left\{10s-1,\ \max_{3\le m\le3s}
 \min\left(F_s(m),\left\lfloor\frac{s(D(m)+3)-m}{2}\right\rfloor\right)\right\}.} \label{eq:unified-R4-4}
\end{equation}
\end{proposition}
\begin{proof}
When $s=1$, Theorem \ref{thm:sumall} excludes the case. If \eqref{eq:triangle-relation} holds, Lemma B.10 of the supplementary material \cite{Supplement} gives $p<10s$. Otherwise, apply the local phase-reduction argument in Section \ref{sec:triangle} and choose a minimal configuration with nonzero defect. Let the numbers of distinct nonzero residues on the three edges be $r_1,r_2,r_3$, with $m=r_1+r_2+r_3$. Let $z_i$ count $Q$ blocks on edge $i$ with residue zero modulo $q$, and $a_i(v)$ count blocks of residue $v$, with $Z=z_1+z_2+z_3$ and $M_i=\sum_{v\ne0}a_j(v)a_k(-v)$ ($\{i,j,k\}=\{1,2,3\}$). Denote by $t_i$ the number of positions in $Q$ on edge $i$ and $P$ on the other two edges, and by $d_i$ the number of positions in $P$ on edge $i$ and zero-residue $Q$ on the other two edges. No position belongs to all three $P$. Each zero block takes $\delta$ at most once, so $t_i\le z_i$. The $x$ labels of two blocks determine the difference on $P$ of the third edge, so a pair of blocks contributes at most one position. Thus
\[
\max(0,p-t_j-t_k-M_i)\le d_i\le z_jz_k,\qquad
t_i+d_j+d_k\le qz_i.
\]
In particular, $p\le z_j+z_k+z_jz_k+M_i$ and $3p\le n+\sum_i t_i\le n+Z$. Since $Z\le3s-m$, it follows that
\[
 2p\le s(q+3)-m.
\]
Let $t\ge u$ be the two largest $r_i$. After adding 1 to each zero multiplicity, both multiplicity lists have sum $s+1$, with $t+1,u+1$ positive entries, respectively. Their inner product under pairing opposite residues is maximized by retaining 1 in each positive entry and concentrating the remainder in the same entry, giving $p+1\le(s+1-t)(s+1-u)+u$. Since $t+u\ge\lceil2m/3\rceil$, for a fixed sum the right-hand side is maximized by balancing the variables, and its maximum decreases with the sum; hence $p\le F_s(m)$. On the other hand, $D_0$ must drop rank modulo $q$, or Lemma \ref{r16:lift} permits phase reduction. Take a nonzero full-rank minor of order $l\le m$, whose absolute value is divisible by $q$. Lemma \ref{r16:minor} bounds its absolute value by the product of at most $\lfloor m/3\rfloor$ positive integers of total sum at most $m$ and requires $m\ge3$. Filling the sum and balancing factors gives $q\le D(m)$ (if there are too few factors, a factor at least 4 may be split into 2 and the remainder). Substitution in the preceding counting bounds gives \eqref{eq:unified-R4-4}. The full derivation is in Sections B.3.4 and C.1 of the supplementary material \cite{Supplement}.
\end{proof}

\begin{theorem}\label{thm:asymnew}
Let $\kappa=(2048/27)^{1/4}$. For each $\varepsilon>0$ and all sufficiently large $s$, if $p>q\ge5$ is prime, $s<p$, $a,b\ge1$ and $\BH(p+sq,p^aq^b)$ exists, then
\[
 p\le s^2-(\kappa-\varepsilon)s^{3/2}.
\]
where the threshold for $s$ depends only on $\varepsilon$.
\end{theorem}
\begin{proof}
Fix a cycle decomposition for each pair (use the same positions for its reverse) and write $A=(\zeta_{q^b}^{y_{ic}})$. All inner products between distinct rows or columns have modulus $p$.

First estimate grouped inner products. Let $V$ be a unit-modulus matrix with inner product modulus at most $B_0$ between distinct rows. For uniform ordered distinct row pair $(i,j)$ and independent uniform $k$, group by $x$ differences,
\begin{equation}\label{r17:eq:avgroup}
 \mathbb E_{i,j,k}\sum_G\left|\sum_{c\in G}A_{ic}V_{ck}\right|^2
 \le n+B_0sq/n .
\end{equation}
Expanding the left-hand side, the diagonal contribution is $n$. For fixed distinct columns $c,d$, first sum over $i,j$. Group by the column-pair $x$ difference; each group has size $L=qd+e$ (here $d$ counts $Q$ in the group). Each $i$ in the group corresponds to $L-1$ choices of $j$, and $\left|\sum_{i\in G} A_{ic}\overline{A_{id}}\right|=e$, since the $d$ full $Q$-cycles each contribute zero and at most one $P$ position contributes a root of unity. The total group contribution is at most $sq$. Sum over $k$ and divide by $n^2(n-1)$ to get \eqref{r17:eq:avgroup}. The singletons together contribute at most $p$ terms; first averaging over $k$, their mean square is at most $p+B_0p^2/n$. There are at most $s$ other groups. By Cauchy's inequality and the triangle inequality for root mean squares,
\begin{equation}\label{r17:eq:avnorm}
 \frac{\|AV\|_F}{n}\le\sqrt{p+B_0p^2/n}+\sqrt{s(n+B_0sq/n)}.
\end{equation}

If \eqref{eq:triangle-relation} holds, Theorem \ref{ext:2:t3} gives $p=O(s)$ independently of $q,a,b$. Otherwise Lemma \ref{r16:triangle} yields $p\le s^2+2s$. Choose three directed edges with nonzero sum of constants; the three $P$ sets have no common position, and at most $3s$ positions lie in exactly two $P$ sets, since in each $Q$ on each edge at most one position has adjusted $y$ difference equal to nonzero $\delta$. Thus $3p\le n+3s$, or $2p\le s(q+3)$. If the assertion fails, a sequence of counterexamples exists for fixed $\varepsilon>0$ with $s\to\infty$ (only $0<\varepsilon<\kappa$ is needed). By $p\le s^2+2s$ the lower limit of $(s^2-p)/s^{3/2}$ is nonnegative, and the upper bound is $\kappa-\varepsilon$. Pass to a convergent subsequence with $p=s^2-(c+o(1))s^{3/2}$ and $0\le c\le\kappa-\varepsilon$. From $2p\le s(q+3)$ obtain $q\ge(2-o(1))s$. In \eqref{r17:eq:avnorm} take $V=A^*,B_0=p$; the left side is $\sqrt{n+(1-1/n)p^2}$. If $q/s$ is bounded, division by $p$ gives first-term upper limit at most $1/\sqrt3$ and second term tending to zero, a contradiction. Hence $q/s\to\infty$; the first term divided by $p$ tends to zero and the second equals $(1+o(1))\sqrt{q/s^2}$. By $q<p$,
\begin{equation}\label{r17:eq:scales}
 q\sim s^2,\qquad n\sim s^3.
\end{equation}

We next estimate the intersection count for three rows. Let $C=(AA^*-sqI)/p$ and $D_1=(A^*A-sqI)/p$ be root-of-unity matrices, with $CA=AD_1$. For $V=D_1$ take $B_0=n$ in \eqref{r17:eq:avnorm}, giving $\|CA\|_F^2/n^2=O(s^4)$. The same holds for every $u\in \mathbb Z_{q^b}^\times$ and corresponding entrywise power $A_u,C_u$. Write $g_{ic}=\#\{j\ne i:c\in P_{ij}\}$. In $(C_uA_u)_{ic}\overline{(A_u)_{ic}}$, terms counted in $g_{ic}$ contribute 1 each; the others average over primitive characters to $1,0$ or $-1/(q-1)$. Hence
\[
 g_{ic}\le \mathbb E_u|(C_uA_u)_{ic}|+n/(q-1),\qquad
 \sum_{i,c}g_{ic}^2=O(n^2s^4).
\]
Let $T=|P_{ij}\cap P_{ik}\cap P_{jk}|$ denote the intersection count for three uniform ordered distinct rows. Then $\mathbb E T\le\sum g_{ic}^2/[n(n-1)(n-2)]=O(s)$.
For fixed $(i,j,k)$ denote by $c_{ik}$ the common $y$ difference between rows $i,k$ on $P_{ik}$. For $c\in P_{ij}$ multiply $(A_u)_{ic}\overline{(A_u)_{kc}}$ by $\zeta_{q^b}^{-uc_{ik}}$; each of the $T$ common positions contributes one, and the average over $u$ at other positions is at least $-1/(q-1)$. Multiplication by this root does not change the absolute value of the sum; thus $T\le\mathbb E_u|\sum_{c\in P_{ij}}(A_u)_{ic}\overline{(A_u)_{kc}}|+p/(q-1)$. Expand the squared absolute value and use the column Gram matrix: diagonal contributions sum to $np$ and distinct-column contributions are at most $p(p-1)p$. Summing over $k$ is therefore at most $np+p^3$. Consequently
\begin{equation}\label{r17:eq:condT}
 \mathbb E_{k\ne i,j}T\le\sqrt{(np+p^3)/(n-2)}+p/(q-1)=O(s^{3/2}).
\end{equation}
The column direction is analogous.

Call the $x$ difference on each $Q$ a label. There are $s-l_i$ distinct labels on the three edges, respectively. When the third edge lies in $P$, remove common $P$ positions and positions where exactly one of the other edges belongs to $Q$; at least $p-T-2s$ positions then have $Q$ on both first edges. Their label pairs are distinct because they determine distinct $P$ differences on the third edge; at most $s$ of them can occur again on three $Q$ sets. Classify simultaneous $Q$ positions by label triples. The number $M$ of classes satisfies
\begin{equation}\label{r17:eq:Mtag}
 M\le(s-l_1)(s-l_2)-p+T+3s.
\end{equation}
The three edges may be permuted arbitrarily. Fix an edge, use $M\ge0$ and $(s-l_1)(s-l_2)\le s(s-l_1)$, and average over the third vertex; \eqref{r17:eq:condT} gives $sl_1\le s^2-p+O(s^{3/2})+3s$. Thus $l=O(\sqrt{s})$ on every edge, uniformly. By $\mathbb ET=O(s)$ and Markov's inequality, for any $\eta>0$, outside a vanishing fraction of triangles any two edges satisfy $l_1+l_2\le(c+\eta)\sqrt{s}$. If the proportion of edges with $l>(c/2+\eta)\sqrt{s}$ were at least $\delta_0>0$ on a subsequence, their graph would have $\sum_i d_i\ge\delta_0 n(n-1)$. By $\sum_i d_i(d_i-1)\ge(\sum_i d_i)^2/n-\sum_i d_i$, division by $n(n-1)(n-2)$ shows at least $\delta_0^2-o(1)$ of ordered triangles contain two such edges, contradiction. Hence such edges have proportion $o(1)$.

Take $c<\lambda<\kappa$ and put $U=\min\{1,2l/(\lambda\sqrt{s})\}$ on each edge. Select row or column direction equally and then three distinct ordered vertices; write the three edge $U$ values in descending order $x\ge y\ge z$. Let $Z$ be the sum of squared class lengths when simultaneous $Q$ positions are classified by label triples. For edges corresponding to $x,y$ denote their label defects by $l_1,l_2$. For fixed $\lambda-c>0$, by $\mathbb ET=O(s)$ and Markov's inequality, apart from a fraction $O(s^{-1/2})$ of triangles, $T/s^{3/2}\le(\lambda-c)/4$ holds. Since $l_1l_2=O(s)$, for sufficiently large $s$, \eqref{r17:eq:Mtag} gives
\[
 \frac{M}{s^{3/2}}\le c+\frac{\lambda-c}{2}-\frac{l_1+l_2}{\sqrt{s}}\le\lambda\left(1-\frac{x+y}{2}\right)-\frac{\lambda-c}{2}.
\]
Here $U\le2l/(\lambda\sqrt{s})$ and $M\ge0$, so $x+y<2$. The number of positions where all three $Q$ occur is at least $n-3p$. Cauchy--Schwarz gives
\[
 \frac{Zs^{3/2}}{n^2}\ge\frac{(1-3p/n)^2}{\lambda}\frac2{2-x-y}.
\]
The implicit constants above are independent of $q,a,b$. On the other hand, any pair of distinct columns counted by $Z$ puts the three rows in the same $x$ difference group of that column pair. For each ordered distinct column pair, within one label group there are $L(L-1)(L-2)$ ordered triples of distinct rows. Divide by $n(n-1)(n-2)$, exchange the two directions, and average; the diagonal terms are at most $n$, hence
\[
 \mathbb EZ\le n+\frac{\mathbb E_{\rm pair}\sum L(L-1)(L-2)}{n-2}.
\]
For group length $L=qd+e$, $L(L-1)(L-2)\le q^3d^3$ and $\sum d^3\le(l+1)^3+s$ hold because concentrating multiplicities above one in a single group maximizes the sum. By \eqref{r17:eq:scales} and $l=O(\sqrt{s})$, exceptional edges truncated by $U$ contribute $o(1)$, giving
\begin{equation}\label{r17:eq:upperZ}
 \frac{s^{3/2}}{n^2}\mathbb EZ\le\frac{\lambda^3}{8}\mathbb E_{\rm pair}U^3+o(1).
\end{equation}
The lower bound is at least $(1-3p/n)^2/\lambda$ on a proportion $1-o(1)$ of the triangles, while \eqref{r17:eq:upperZ} gives a corresponding upper bound on the expectation; hence $\mathbb E_{\rm pair}U^3$ has positive lower limit.

Set $t_0=3/4$, $R_0=256/27$ and $f(u)=u-t_0$ ($u\le t_0$), $f(u)=(24u-12)(u-t_0)$ ($u\ge t_0$). Section C.2 of the supplementary material \cite{Supplement} proves by subdivision substitutions and nonnegative polynomial coefficients that
\[
 \frac6{2-x-y}\ge R_0(x^3+y^3+z^3)+f(x)f(y)+f(y)f(z)+f(z)f(x).
\]
The average product of $f(U)$ on two edges incident to one vertex is at least $-O(1/n)$, since including coincident endpoints gives the square of the mean. Removing the exceptional triangles above changes this by only $o(1)$. Thus $s^{3/2}\mathbb EZ/n^2\ge R_0\mathbb E_{\rm pair}U^3/\lambda-o(1)$. Comparing both expectation estimates and taking limits yields $\lambda^4\ge8R_0=2048/27$, contrary to $\lambda<\kappa$. All constants are independent of $q,a,b$. The detailed derivation of group inner products, exceptional triangles and polynomials appears in Section C.2 of supplement \cite{Supplement}.
\end{proof}

\phantomsection\label{r6:local-general-cor}Further, let $p,q$ be distinct odd primes, $2\le s<p$, $a,b\ge1$, without restricting the relative sizes of $p,q$. If $\BH(p+sq,p^a q^b)$ exists and $q>3^s$, then \eqref{eq:triangle-relation} holds. Indeed, there are at most $3s$ nonzero entries on three edges, and the minor order is $l\le3s$. The product in Lemma \ref{r16:minor} is at most one when $j=0$ and at most $(l/j)^j\le3^{l/3}\le3^s$ when $0<j\le l/3$, using the monotonicity of $x\log(l/x)$ on $0<x\le l/3$. Thus a nonzero full-rank rational minor remains nonzero modulo $q$, so ranks agree over both fields. Local descent as in Section \ref{sec:triangle} excludes nonzero defects.
Since $s\ge2$, we have $q\ge11$. Lemma \ref{r16:vector} imposes no additional restriction on the ordering of $p,q$, and applies directly. Let $c=\sqrt{2q+1}-1$. Its radical upper bound gives
\[
 \sqrt{p^2+psq+sq}\le p+sc,
 \qquad p(q-2c)\le sc^2-q.
\]
Let $t=\sqrt{2q+1}$; then $q-2c=(t-1)(t-3)/2>0$. Substitute $c=t-1$ and cancel to obtain
\[
 p\le\frac{sc^2-q}{q-2c}
 =2s-1+\frac{4(s-1)}{\sqrt{2q+1}-3}= B(s,q).
\]
The hypothesis $p>q$ of Theorem \ref{ext:2:t3} is not used here.

\begin{theorem}\label{thm:large-s-bound}
Let $p>q\ge5$ be distinct primes, $a,b\ge1$, $7\le s<p$. If $\BH(p+sq,p^aq^b)$ exists, then
\[
p\le(s-3)^2+3.
\]
\end{theorem}
\begin{proof}
Suppose, to the contrary, $p>(s-3)^2+3$. First establish triangle consistency. If there is a minimal nonzero-defect configuration, retain the notation $m,r_i$ of Proposition \ref{ext:4:t2}. The integer-lifting checks of Lemma B.7 of the supplementary material \cite{Supplement} give $m\ge7,8,10,11$, respectively, for $q=5,7,11,\ q\ge13$: successively delete variables occurring only once together with their equations (restore them in reverse order after an integer lift has been found), and enumerate the remaining three groups of nonzero residues and all admissible zero-sum triples. For configurations with $m\le10$, Lemma \ref{r16:minor} bounds the absolute value of each nonzero minor by 36. Thus for $q\ge37$ the rational and modulo $q$ ranks agree. For $q<37$, the program first computes the rank modulo auxiliary prime 10007 (since $10007>36$, this equals the rational rank) and compares it with the rank modulo the target prime $q$. The enumeration table in Lemma B.7 of the supplement shows that the two ranks agree throughout $q=5,m\le6$, $q=7,m\le7$, $q=11,m\le9$ and $13\le q\le31,m\le10$. Lemma \ref{r16:lift} therefore permits integer lifting and phase reduction, contradicting minimality of the local configuration. If $m\ge11$, the two largest group sizes sum to at least 8, and the $p+1$ bound of Proposition \ref{ext:4:t2} directly gives $p\le(s-3)^2+3$, a contradiction. If $q=5,7,11$, the nonzero defects in $s\ge8,10,12$ are excluded respectively by $2p\le s(q+3)-m$. The remaining finite configurations are enumerated using positive integer partitions of $s-z_i$ on each edge, the above two-block matching and capacity inequalities, and the residue-kernel lifting check. Lemma B.8 of the supplement gives the complete enumeration; the four cases $(s,p,q)=(8,29,7),(8,31,7),(8,29,11),(8,31,11)$ are already excluded by determinant norms. The matrices in question must therefore satisfy triangle consistency.

By Theorems \ref{ext:2:t3} and \ref{thm:q5linear}, in the consistent case $p<10s$ (even $p<7s$ when $q\ge7$). For $s\ge16$ this already contradicts our assumption. Thus only the prime pairs with $7\le s\le15$, $(s-3)^2+3<p<10s$ and $5\le q<p$ must be enumerated, using $p\le B(s,q)$ for $q\ge7$. For the remaining cases, check the original and projected determinant norms, the common row and column sum norms and the common multiplicity equations in succession. When the hypotheses of Lemma \ref{r16:support} hold, test all autocorrelations of vectors of length $q$; otherwise reduce the phase separately by coset. The table in Lemma B.11 of the supplementary material \cite{Supplement} and an independent enumeration program give all finite steps; weighted joint difference counting then excludes the remaining candidate multiplicities. Nonexistence follows in the stated range.
\end{proof}

\subsection{Row and column classes of ternary projections}\label{sec:three-class}

Lemmas 2.2 and 2.3 of \cite{BCNS} provide the ternary projection and block Gram matrix of $\BH(16,15)$ (i.e. $p=5,s=2,a=1$). We consider two $p$ cycles and extend the analysis to arbitrary powers of $p$. Let $p\ge5$ be prime, $2\le s<p$, $n=2p+3s$, $a\ge1$. Suppose $H=(\zeta_{p^a}^{x_{ij}}\omega^{y_{ij}})\in\BH(n,3p^a)$, where $\omega=\zeta_3$, and put $A=(\omega^{y_{ij}})$. By \cite{LL} and $s<p$, each row or column difference zero sum contains exactly two $p$ cycles and $s$ three-cycles. Since $3\nmid n$, multiplying rows and then columns by third roots of unity makes the row and column sums of $y$ zero modulo three. Once the row sums are zero, the sum of the column sums is zero, so the sum of the column constants added in the second step is also zero, leaving row sums unchanged. The sum of the constant $y$ differences on the two $P$ multiplied by $p$ is zero modulo three, so they are opposites. Hence the three multiplicities in any row or column difference can only be
\[
 (n-2s,s,s)\quad\text{or}\quad(s,p+s,p+s).
\]
The two Hamming distances (numbers of unequal coordinates) are $2s$ and $n-s$, respectively. Since $4s<n-s$, the relation of distance $2s$ together with equality is an equivalence relation. If $n>6s$, there are at most three classes: otherwise four representatives have at most five unequal pairs out of six in each column, implying $6(n-s)\le5n$. Denote the row-class sizes by $m_i$. Then
\begin{equation}\label{eq:twogram}
 AA^*=3sI+pG,\quad A^*A=3sI+pG',\quad GA=AG',\qquad G=3\operatorname{diag}(J_{m_i})-J.
\end{equation}
and $G'$ is defined analogously using the column classes.

\begin{lemma}\label{lem:twobound}
Let $p\ge5$ be a prime, $a\ge1$, $3\le s<p$ and $n=2p+3s>6s$. If $\BH(n,3p^a)$ exists, every row or column class has size at most $\lfloor(s+1)^2-2s/3\rfloor$.
\end{lemma}
\begin{proof}
Transpose if necessary so that the largest among all row and column classes is a row class of size $m$. Since $3\nmid n$, $3m>n$. Suppose $m>(s+1)^2-2s/3$. Let $P_0$ be the orthogonal projection that subtracts the mean within this class and sets all other rows to zero. By $P_0G=0$ and equation \eqref{eq:twogram}, $A^*P_0A/(3s)$ is an orthogonal projection annihilating the image of $G'$. If column $j$ belongs to a column class of size $f$, then $G'e_j$ equals 2 in this class and $-1$ elsewhere, with squared norm $n+3f$. Hence
\[
 \|P_0Ae_j\|^2\le3s(1-4/(n+3f))\le3s(1-2/(3m)).
\]
If the three symbols of this column occur $a_0,b_0,c_0$ times in the largest row class, the left-hand side equals $3(a_0b_0+b_0c_0+c_0a_0)/m$. Let $e=m-\max(a_0,b_0,c_0)$; then $e(m-e)\le s(m-2/3)$. If $s+1\le e\le2m/3$, concavity makes it sufficient to check the endpoints, giving respectively $(s+1)(m-s-1)>s(m-2/3)$ and $2m^2/9>sm$ (using $m>9s/2$), both contradictory. Therefore $e\le s$.

Relative to the columnwise modal symbols, denote the set of changed positions of row $i$ by $S_i$, of size $t_i$. The distance of two rows is $2s$, so at most one row has $t_i<s$. If some row satisfies $t_i=s+b$ and $b\ge1$, its set intersects the changed positions of each of at least $m-2$ rows of size at least $s$ in at least $\lceil b/2\rceil$ positions. At each position at most $s-1$ other rows have a change. Thus
\[
 m-2\le(s+b)(s-1)/\lceil b/2\rceil\le(s+2)(s-1),
\]
contradicting $m>(s+1)^2-2s/3$. Hence every $t_i\le s$, and the distance condition implies each $t_i=s$ with pairwise disjoint changed supports. Thus $n\ge sm\ge3m>n$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:two-bound}
Let $p\ge5$ be prime, $a\ge1$, $3\le s<p$. If $\BH(2p+3s,3p^a)$ exists, then
\[
2p+3s<3s^2+4s+3.
\]
\end{corollary}
\begin{proof}

If $n\ge3s^2+4s+3$, then $n>6s$; the largest class size $m>n/3\ge(s+1)^2-2s/3$ contradicts Lemma \ref{lem:twobound}.

\end{proof}

\begin{lemma}\label{lem:twocol}
Let $p\ge5$ be a prime, $a\ge1$, $3\le s<p$ and $n=2p+3s>6s$. If $\BH(n,3p^a)$ exists, transpose if necessary and take row-class sizes $m_1=m\ge m_2\ge m_3\ge0$ (padding with zeros if fewer than three classes), where $m$ is at least every column-class size. Set $z=m_1m_2+m_1m_3+m_2m_3$. Then
\begin{equation}\label{eq:twodet}
 \det(AA^*)=(3s)^{n-2}(9s^2+6psn+3p^2z),
\end{equation}
and the sums and pairwise-product sums of the row- and column-class sizes agree, respectively $n,z$. Furthermore there is a column (whose column class has size $f$) with three color multiplicities $u_r,v_r,w_r\in\Z_{\ge0}$ in each row class satisfying $u_r+v_r+w_r=m_r$ ($1\le r\le3$) and $f>0$. Let $E=m-\max(u_1,v_1,w_1)$, $a_r=u_r+v_r\omega+w_r\omega^2$, $X_r=u_rv_r+u_rw_r+v_rw_r$ and $S_1=\sum_ra_r$. Then
\begin{align}
 m-2&\le(s+2)(E-1),\label{eq:twoE}\\
 \sum_{r:m_r>0} X_r/m_r&\le s(1-2/(3m)),\label{eq:twoX}\\
 \sum_{r<t}|a_r-a_t|^2&=6s+p(n+3f),\label{eq:moment1}\\
 \sum_r m_r|3a_r-S_1|^2&=3s(n+3f)+p\{2n(n+3f)-6z\}.\label{eq:moment2}
\end{align}
\end{lemma}
\begin{proof}
If fewer than three classes occur, pad with empty classes (the three color counts of each empty class are zero). The matrix $G$ is obtained by congruence of $3I_3-J_3$ with the indicator matrix of the three classes. Its rank is at most 2, its trace is $2n$, and the sum of its principal minors of order two is $3z$. Hence $G^3=2nG^2-3zG$, giving equation \eqref{eq:twodet}. The matrices $G'$ and $G$ are cospectral and hence have the same $n,z$.

Choose column $j$ in the largest class having the most non-majority entries, namely $E$. If each row differs in at most $s$ places, the distance argument of Lemma \ref{lem:twobound} gives $n\ge sm\ge3m>n$, contradiction. Thus choose a row with $s+b,b\ge1$ modifications, intersecting at least $m-2$ rows in at least $\lceil b/2\rceil$ modified positions each; every position has at most $E-1$ other modified rows, giving \eqref{eq:twoE}. Replace the projection in Lemma \ref{lem:twobound} by the orthogonal projection subtracting the mean in each nonempty row class. It still annihilates $G$, yielding \eqref{eq:twoX}. By \eqref{eq:twogram}, $A^*G^i A=3sG'^i+pG'^{i+1}$. Set $v=Ae_j$; then $v^*Gv=\sum_{r<t}|a_r-a_t|^2$, and $Gv$ is constant $3a_r-S_1$ on class $r$. Also $G'_{jj}=2,\ (G'^2)_{jj}=n+3f$; substitution into $i=1,2$ gives the last two formulas.
\end{proof}

\subsection{Rank restrictions}

\begin{proposition}\label{thm:32rank}
Fix $a\ge1$. If $\BH(32,7^a5^b)$ exists, let $b$ be the smallest positive integer for which it exists. Normalize the row and column sums of the $5^b$ exponents to zero, and write $Y$ for the matrix modulo 5. Then
\[
 b\ge2,\qquad 2\le\operatorname{rank}_{\F_5}Y\le15.
\]
If $b=2$, there are at least five distinct row types of $Y$ whose multiplicities are not divisible by 5; the same holds for columns.
\end{proposition}

\begin{proof}
If the row constants satisfy \eqref{eq:triangle-relation}, row normalization gives $AA^*=25I+7J$. Now $(A^*A-25I)/7$ is a rank-one positive semidefinite matrix with all diagonal entries one and entries $5^b$-th roots. Write this rank-one matrix as $zz^*$ and choose $z$ as its first column (first entry one); then $z_i\in\mu_{5^b}$. Replacing $A$ by $A\operatorname{diag}(z)$ preserves $AA^*$ and gives $A^*A=25I+7J$. The common row and column sum must satisfy $\alpha\bar\alpha=249=3\cdot83$. As the order of three modulo five is four, complex conjugation fixes every prime ideal above three, forbidding odd valuation. When $b=1$ the relation holds automatically, so $b\ge2$.

The exponent sum for every row pair is zero. The five low-digit differences on each $Q$ are equal, so if the constant on $P$ is $c$, then $7c\equiv0\pmod5$, that is, $c\equiv0\pmod5$. The low-digit difference on every $Q$ is therefore constant, and the self inner product of any row difference is zero modulo 5. The row vectors sum to zero and $5\nmid32$, so each row lies in the span of row differences. Polarizing two differences relative to the same reference row gives $YY^T=0$; transposition gives $Y^TY=0$. All rows also lie in the orthogonal complement of the all-ones vector; this nondegenerate 31-dimensional space therefore gives rank at most 15. If the rank is at most one, write $Y=uv^T$ and lift $u,v$ entrywise to integer vectors using fixed representatives. Subtract the lifted outer product from the original exponents and divide by 5: if rows satisfy $u_i=u_j$ the subtracted difference is zero; otherwise $v_c$ is zero on $P$ and constant on each $Q$. Choosing the representative of zero to be zero preserves the constancy on $P$ and the full five-cycles on $Q$, producing a matrix with smaller exponent, a contradiction.

Let $b=2$. The distinct row types are $u_i$ with multiplicities $m_i$. By $Y^TY=0$ and zero column sums, $\sum_i m_i u_i^Tu_i=0,\sum_i m_i u_i=0$. If the number of row types with nonzero multiplicity modulo 5 is $k\le4$, retain only those types. On $\F_5^k$ take the nondegenerate diagonal form with weights $m_i$; all columns are mutually orthogonal and self-orthogonal, and orthogonal to the all-ones vector of self-inner product 32. Thus the column-space dimension is at most $\lfloor(k-1)/2\rfloor\le1$, and the retained types lie on the same line through the origin. If one of these row types is nonzero, its coordinates cannot all coincide because its row sum is zero. Choose two columns with different coordinates in this type. Their difference is injective on the line. The occurrence count of this nonzero difference should be divisible by 5, but modulo 5 equals the nonzero multiplicity of the type, a contradiction. Hence only the zero type has multiplicity not divisible by 5.

For a row pair let $a(t)$ be the number of its five $Q$ blocks with low-digit difference $t$, and let $c$ be the original $y$ difference on $P$. Then
\[
 7c+5\sum_{t=0}^4ta(t)\equiv0\pmod{25},\quad
 5a(t)+7[t=0]=\#\{j:Y_{ij}-Y_{i'j}=t\}.
\]
Thus $c$ depends only on the two low-digit row types and $c=0$ for equal types. Put $C=(AA^*-25I)/7$. Same-type blocks are all-ones blocks and distinct-type blocks are constant blocks of fifth roots of unity. If the directed product of phases between three row groups is not 1, apply a Galois automorphism to make its real part $\cos(4\pi/5)$; the transformed Gram matrix remains positive semidefinite. Compress to the normalized indicator vectors of the three row groups, obtaining diagonal entries $25+7m_i$ and off-diagonal entries $7\sqrt{m_im_j}$ times the respective phases. Expanding the determinant of order three and using its nonnegativity gives
\[
 625(25+7(m_1+m_2+m_3))\ge343m_1m_2m_3(5+\sqrt5)/2.
\]
Divide both sides by $m_1m_2m_3$. The left-hand side decreases in each variable; both $(5,5,5)$ and $(2,5,10)$ fail the inequality. Hence the phase product must equal 1 whenever the sizes are componentwise at least those triples. If $k\le4$, nonzero row types have positive multiplicities divisible by 5; thus they satisfy triangle consistency and row phase adjustments make their mutual blocks all-ones. The zero row-type multiplicity is congruent to 2 modulo 5. If it is at least 7, all triangles are consistent. If it is exactly 2, group the remaining 30 rows by their phase relative to the zero type; each group has size divisible by 5 and there are at most 5 groups. If there are two or more groups, one has at least 10 rows and another at least 5, forming with the zero type an inconsistent triangle contrary to the inequality. If there is only one group, all triangles are consistent. Both cases contradict the norm obstruction at 249. Hence $k\ge5$, and transposition gives the analogous result.
\end{proof}
The higher-phase part only imposes restrictions on candidate matrix structures and does not directly exclude any particular higher phase exponent; it does not constitute a complete determination for order 32. Section B.4 of supplementary material \cite{Supplement} gives three pairwise orthogonal rows of phase 175 whose directed constants have nonzero sum; thus the parameter cannot be excluded by the local three-row condition alone.

\section{\texorpdfstring{Nonexistence of $\BH(p+sq,p^aq^b)$}{Nonexistence at order p+sq}}\label{sec:sum}
\subsection{\texorpdfstring{Nonexistence of $\BH(p+q,p^aq^b)$}{Nonexistence at order p+q}}

\begin{theorem}\label{thm:sumall}
Let $p,q$ be distinct primes and $a,b$ positive integers. Then $\BH(p+q,p^aq^b)$ does not exist.
\end{theorem}
\begin{proof}
Suppose $H\in\BH(p+q,p^aq^b)$. Interchanging $p,q$ and $a,b$ simultaneously leaves the problem unchanged, so assume $p<q$. If $(p,q)=(2,3)$, the classification of order-five complex Hadamard matrices \cite{Haagerup} states that every such matrix is equivalent in the usual complex Hadamard sense to the Fourier matrix $F_5$. Row and column permutations and multiplication by unimodular scalars preserve the set of products $H_{ic}H_{jd}\overline{H_{id}H_{jc}}$, and this set for $F_5$ contains a primitive fifth root, contradicting $5\nmid 2^a3^b$.

Henceforth $q\ge5$. Write $H_{ic}=\zeta_{p^a}^{x_{ic}}\zeta_{q^b}^{y_{ic}}$ and $n=p+q$. By the two-prime zero-sum decomposition in \cite{LL} (also for $p=2$), the zero sum of every distinct row or column pair decomposes into exactly one $p$ cycle $P$ and one $q$ cycle $Q$. Indeed, nonnegative integers $i,j$ satisfying $ip+jq=p+q$ must have $i=j=1$. The $y$ difference on $P$ is constant; because all $y$ differences on $Q$ are distinct, that constant occurs at least $p$ times in the entire row difference and each other value occurs at most once, so it is uniquely determined. For any three rows take their three differences in a common orientation and subtract the respective $y$ constants on $P$. The adjusted differences in each column sum to some $\delta\in C_{q^b}$. If $\delta\ne0$, among all local configurations with these three directed differences, blocks, and pointwise sums choose one with minimal $b$; it need not extend to a full BH matrix. Summing over columns modulo $q$ gives $n\delta=0$, hence $q\mid\delta,\ b\ge2$. The $y$ difference on $Q$ of edge $i$ is constant $r_i$ modulo $q$. Form the integer matrix $B$ with each row indicating the column's membership in the three $Q$; then $Br=0\pmod q$. All nonzero minors of a three-column $0,1$ matrix have absolute value at most two: the first- and second-order cases are immediate; for a third-order submatrix $T$, adjoin an all-one row and column and replace the inner block by $J-2T$. The resulting fourth-order $\{1,-1\}$ matrix has determinant satisfying $8|\det T|\le16$ by Hadamard's bound. Since $q\ge5$, the ranks modulo $q$ and over the rationals agree. Lemma \ref{r16:lift} gives $B\tilde r=0$ and $\tilde r\equiv r\pmod q$. Subtract $\tilde r_i$ on each $Q$ and divide the three differences by $q$; each $Q$ remains a full $q$ cycle, while the column sums are nonzero $\delta/q$, contradiction. The column argument is identical.

Therefore the $P$ constants of any three directed row differences sum to zero, likewise for columns. Denote the row-pair constants by $c_{ij}$. Then $c_{ji}=-c_{ij}$ and $c_{ij}=c_{i1}-c_{j1}$; subtract $c_{i1}$ from each row to zero its pairwise constants. Apply the same operation columnwise; column phase adjustments preserve row differences. Put $A=(\zeta_{q^b}^{y_{ic}})$. From the normalized row and column differences, $AA^*=A^*A=qI+pJ$. Using $A(A^*A)=(AA^*)A$ gives $AJ=JA$, so a common row and column sum $\alpha$ exists. Applying $AA^*$ to the all-ones column gives
\[
 AJ=JA=\alpha J,\qquad |\alpha|^2=p^2+pq+q.
\]
Group each ordered distinct row pair by equal $x$ differences. The $x$ difference is constant on $Q$ and $x$ differences on $P$ are distinct. Thus the unique non-singleton group $G$ has length $q+e$, where $e\in\{0,1\}$, and the remaining $p-e$ groups are singletons. For each group $B$ of the ordered row pair $(i,j)$, put $F_B=\sum_{c\in B}A_{jc}$. Define the same quantities for column pairs. Expanding squared absolute values and interchanging the counting directions using zero alternating rectangle differences gives
\[
 \sum_{\text{ordered pairs in both directions}}\left\{\sum_B(|F_B|^2-|B|)-qe\right\}=0.
\]
Indeed, for fixed distinct columns $(c,d)$, provided two rows lie in the same group of that column pair, fixing the second row leaves group size minus one choices for the first. In the group $\sum_j A_{jc}\overline{A_{jd}}=e$, so the non-singleton contribution is $(q+e-1)e=qe$. Hence at least one pair satisfies $|F_G|^2\le q+(q+1)e$, giving
\[
 |\alpha|\le p-e+\sqrt{q+(q+1)e}.
\]
For $e=0,1$, subtracting the squares of the respective right-hand sides from $|\alpha|^2$ gives $p(q-2\sqrt q)$ and $(p-1)(q+2-2\sqrt{2q+1})$, both strictly positive, a contradiction.
\end{proof}
Theorem \ref{thm:sumall} extends the circulant result of \cite{HS} to general matrices and arbitrary positive integers $a,b$, including $p=2,3$. Reference \cite{BBS} already handles $p=2,a=1$, and \cite{CMS} gives another proof for $p=2,a=b=1$. The case of order five has also been classified \cite{Haagerup}.

\subsection{\texorpdfstring{Nonexistence of $\BH(p+sq,p^aq^b)$}{Nonexistence at order p+sq}}
\label{sec:psum}

We now discuss nonexistence of $\BH(p+sq,p^aq^b)$ at order $p+sq$ by phase type.

\begin{theorem}\label{thm:combined}
Let $p>q\ge5$ be distinct primes, $a,b\ge1$ and $1\le s<p$. In each of the following cases, $\BH(p+sq,p^a q^b)$ does not exist:
\begin{enumerate}[label=(\roman*)]
\item $1\le s\le4$;
\item $s=5$, except that $(p,q)=(7,5)$ and $b\ge2$ are not covered by this conclusion;
\item $s=6$, except that $(p,q)\in\{(7,5),(11,5),(13,5),(11,7),(13,7)\}$ is not covered by this conclusion;

\end{enumerate}
\end{theorem}

\begin{proof}
The case $s=1$ is excluded by Theorem \ref{thm:sumall}. Set $2\le s\le6$. First test triangle consistency by local integer lifting. In the consistent case apply the reduced multiplicities, autocorrelations and support conditions of Lemmas \ref{r16:reduced} and \ref{r16:support}. When the support lies in a single coset of a subgroup of order $q$, restore the full cycles to obtain a multiplicity vector of length $q$; otherwise apply additional multiplicative orbit and joint difference conditions.

When $s=2,3$, every inconsistent configuration must satisfy $p\le s^2+2s$; only $(7,5)$ and six prime pairs need to be checked separately:
\[
(7,5),\ (11,5),\ (11,7),\ (13,5),\ (13,7),\ (13,11).
\]
Use the lists of residues of the $s$ $Q$ blocks on each edge as variables, filter them by the counting conditions in Proposition \ref{ext:4:t2}, and verify integer-kernel lifting for every admissible triple to exclude inconsistent configurations. The same finite local classification applies to $s=4,5$; in the consistent case $p\le B(s,q)$ bounds the primes to a finite range. For multiplicities supported on a single coset, let $w$ be the multiplicity vector after restoring full cycles, with $A_0=\max w_i$, $k_0=n-A_0$ and $D=R+C$. Enumeration must satisfy
\[
\begin{gathered}
\sum_i w_i=n,\qquad \sum_i w_i^2=D,\qquad \sum_i w_iw_{i+t}=C\ (t\ne0),\\
k_0(A_0-s+1)(A_0-s)\le s(s+1)(n-1)(n-2).
\end{gathered}
\]
Enumerate opposite indices in pairs, pruning by residual sums, sums of squares and autocorrelation checks. For higher phases first verify the support-reduction conditions, applying additional multiplicative orbits and difference counting as needed. For the cases $2\le s\le4$ in (i) and (ii), Sections B.1--B.5 of the supplementary material \cite{Supplement} give the local integer lifting, multiplicity filtering and complete checks of orders 27, 36, 51 and 68. The case $s=5$, $(p,q)=(7,5)$ with $b=1$ is excluded by Lemma B.2 of the supplementary material \cite{Supplement}. For (iii), Sections B.7--B.11 of the supplementary material \cite{Supplement} first give a lower bound on the number of local variables and a linear bound $p<10s$. The case $p\ge17$ is already excluded by Lemma B.11 in \cite{Supplement}; for $q\ge11$ only $(p,q)=(13,11)$, namely order 79, remains, and Lemma B.12 of \cite{Supplement} excludes it by local configurations and weighted counting. The remaining prime pairs are precisely the five pairs in (iii). See Appendix B of the supplementary material \cite{Supplement} for the detailed finite screening, individual proofs for exceptional parameters and reproducible checks.
\end{proof}

The exceptions are simply cases not excluded by this theorem. Higher phases for order 32 remain unresolved; see Proposition \ref{thm:32rank} for rank restrictions, and Theorem \ref{thm:large-s-bound} for upper bounds when $s\ge7$.

\begin{theorem}\label{ext:2:t2}
Let $q>5$ be primes, $a,b\ge1$, and write
\[
 R=25+24q,\qquad
 m_0=\gcd\big(\{q-1\}\cup\{\ord_q(\ell):\ell\mid R,\ \ell\text{ is prime and }\ord_q(\ell)\text{ is odd}\}\big).
\]
If any of the following conditions holds, then $\BH(5+4q,5^a q^b)$ does not exist:
\[
 \begin{aligned}
 &11\le q\le347,\quad q\ne67,\\
 &q\ge127,\quad (q-1)/m_0\le2,\\
 &q=7,\quad b=1.
 \end{aligned}
\]
\end{theorem}
The second condition has no upper bound; we do not prove that infinitely many primes satisfy this multiplicative-order condition. When $q=67$, the criteria do not decide existence of $\BH(273,5^a67^b)$ ($a,b\ge1$).

\begin{proof}
For $q\ge11$, Lemma B.4 of the supplementary material \cite{Supplement} establishes \eqref{eq:triangle-relation}; for $q=7,b=1$, it follows directly from Lemma \ref{r16:triangle}. If $q\ge127$ and $(q-1)/m_0\le2$, put $m=(q-1)/2$; then $m\mid m_0$. The multiplicative subgroup of order $m$ modulo $q^b$ fixes $(\alpha)$: for each prime factor of odd order modulo $q$ its decomposition group contains that subgroup; for factors of even order, the valuations at their prime ideals are uniquely determined by the norm $R$. Using the root-of-unity adjustment from Lemma \ref{r16:support}, translate the unique fixed point of the corresponding affine permutation to zero; other orbit lengths are $m$. Retain the common reduced multiplicities $v$ from Lemma \ref{r16:reduced}. Let $\ell_0$ count the removed full $q$-cycles, put $x=v_0$, and let $u_i$ be the multiplicities of nonzero orbits of positive multiplicity with $t=4-\ell_0\in[1,4]$. Then
\[
 x+m\sum_i u_i=5+tq,\qquad x^2+m\sum_i u_i^2\le80m+81 .
\]
Thus $x=5+t+jm$ ($j\ge0$) and $\sum_i u_i=2t-j\le8$. For the multiplicity vector $f$ of any coset of the subgroup of order $q$, write $E_q(f)=(q\sum f_i^2-(\sum f_i)^2)/(q-1)$; the sum of these energies over cosets is $R=48m+49$. If $j\ge1$, the zero-containing coset alone contributes at least $x(x-8)\ge(m+6)(m-2)>R$ ($m\ge63$). If $j=0$, then $\sum_i u_i=2t\le8$. Comparing the coset energies for these integer partitions still gives no solution. Complete energy inequalities and treatment of intersections of external orbits are given in Section B.1.2 of the English supplementary material \cite{Supplement} (the joint proof of Lemma B.5 and Theorem 4.13).
 
For the 66 primes in $7\le q\le347$, the original matrix determinant, projection determinant, norm, orbit multiplicities and preceding large-prime criterion exclude 6, 0, 36, 15 and 8, respectively, leaving $q=67$. The case $q=7$ is counted only for $b=1$. See Section B.1.2 of the supplementary material \cite{Supplement} for finite screening and the conditions for reduction of each case.
\end{proof}

Now let $p,q$ be distinct odd primes, allowing $p<q$ and $q=3$, with exponent of $q$ equal to 1 in the phase, $1\le s<p$ and $a\ge1$. We study ranges and specific parameters not covered by the preceding subsection.

\begin{theorem}\label{BH-B-T1}\label{ext:1:t1}
Let $p,q$ be distinct odd primes and $a\ge1$. If one of the following conditions holds, then $\BH(p+sq,p^a q)$ does not exist:
\[
\text{(i) }s=2;\qquad
\text{(ii) }s=3,\ p\ge5;\qquad
\text{(iii) }s=4,\ p\ge7.
\]
No ordering of $p,q$ is imposed. The third condition does not include $p=5$.
\end{theorem}
\begin{proof}
For (i), when $p>q$, Lemma \ref{BH-B-L4} restricts the parameters to a finite range; when $p<q$, Lemmas A.2 and A.3 of the supplementary material \cite{Supplement} exclude large parameters. The remaining cases are completely checked using the determinant, norm, multiplicity and joint difference conditions of Section \ref{sec:joint-screen}; see Appendix A of the supplementary material \cite{Supplement}. In particular, $p=3<q$ establishes nonexistence for the infinite family $\BH(2q+3,3^a q)$.

For (ii) and (iii), if $p\ge2s+1$ and $q\ge7$, Corollary \ref{ext:1:t2} gives
\[
 (p-2s+1)(\sqrt{2q+1}-3)\le4(s-1),\qquad
 q\le ((2s+1)^2-1)/2.
\]
When $q=3$, Lemma~\ref{BH-B-L4} gives $p<3s^2$. Alternatively, use $M\ge D/n>p+s$ directly. If $p\ge3s^2$, then $w_j+w_{-j}\le C/M<s+1$ (translate a maximal entry to zero). Hence $b=n-M\le s$, while $2s(n-1)=n^2-D\le b(2n-b-1)<2s(n-1)$, a contradiction. It remains to consider unbounded $q$ when $p=2s-1$. For $(p,s)=(5,3)$ or $(7,4)$, Lemma A.4 of the supplementary material \cite{Supplement} excludes $q\ge67$ or $q\ge277$, respectively.
Only finite ranges remain. For $s=3,4$ take $Q_0=67,277$, respectively. By Section~\ref{ext:1:s2} and the preceding lemmas it suffices to enumerate distinct odd primes in
\[
 3\le q<Q_0,\qquad 2s-1\le p\le\max\{3s^2,\lfloor(49s-45)/3\rfloor\}
\]
distinct odd primes within the range. For $q=3$ use $p<3s^2$; for $q=5$ and $q\ge7$ apply the two bounds in Corollary \ref{ext:1:t2}. For $q\ge7$, a coarse bound on $p$ follows by substituting $q=7$ into Corollary~\ref{ext:1:t2}. Apply the original determinant, projected determinant, common row and column sum norm, and orbit multiplicity checks of Section \ref{sec:joint-screen} successively.
\par In the orbit multiplicity test, if $d_0>1$ then any nonzero orbit has at least two points, so its squared multiplicity is at most $C$. Multiplying the color index by a suitable power of a generator of $\F_q^*$ puts the largest multiplicity among nonzero orbits in the first orbit. For $(p,q,s)=(7,37,4)$, $R=1233=3^2\cdot137$ and $\ord_{37}(3)=18$, so all prime ideals over $3$ are fixed under complex conjugation. By $\alpha\bar\alpha=R$, $\alpha\in3\Z[\zeta_{37}]$. Comparing cyclotomic coefficients modulo $3$ shows all $w_i$ congruent; by $\sum_iw_i=n=155$, $w_i\equiv2\pmod3$.
\begin{center}\begin{tabular}{rrrrrrr}
\toprule $s$&Tested&Original det.&Projected det.&Norm&Orbit multiplicities&Remaining\\ \midrule
3&37&0&22&5&10&0\\
4&85&15&0&51&19&0\\ \bottomrule
\end{tabular}\end{center}
\noindent Each parameter is counted only under the first condition that excludes it. This completes (ii) and (iii).
\end{proof}
\begin{theorem}\label{BH-B-T2}
Let $p>q\ge5$ be primes, $p\ge11$ and $a\ge1$. None of the following matrices exists:
\[
              {\BH(p+7q,p^a q),\qquad \BH(p+8q,p^a q)} .
\]
If $p>q\ge7$ and $s=6$, then $\BH(p+6q,p^a q)$ does not exist except possibly for the two cases $(p,q)=(11,7),(13,7)$.
\end{theorem}
\begin{proof}
Lemma \ref{BH-B-L4} restricts the range of $p>q$ to finitely many prime pairs. Check the remaining cases using the determinant, norm, multiplicity and joint difference conditions of Section \ref{sec:joint-screen}. Complete proofs and counts by type are in Appendix A of the supplementary material \cite{Supplement}.
\end{proof}

\subsection{Specific parameters}\label{sec:smallnew}

\begin{corollary}\label{cor:q5linear}
For every pair $(n,p)$ below, $\BH(n,p^a5^b)$ is excluded for all $a,b\ge1$:
\[
\begin{gathered}
 (116,71),(241,151),(316,191),(349,239),(477,347),(491,311),\\
 (153,83),(313,173),(473,263).
\end{gathered}
\]
\end{corollary}
\begin{proof}
The first row violates Theorem \ref{thm:q5linear}. In the second row $p>4s$; the argument for \eqref{eq:triangle-relation} in the proof of Theorem \ref{thm:q5linear} permits normalization and direct use of $3(w_0-p)\le8s$ under its stated conditions. The values $R$ are respectively $113^2,233^2,353^2$; each of the three primes has order four modulo five, hence $\alpha/\sqrt R$ is a root of unity. Modulo $1-\zeta_{5^b}$, $n\equiv\sqrt R\pmod5$, so take the positive sign. Translating to zero, $w_0=\sqrt R+(n-\sqrt R)/5$ is respectively 121, 249, and 377, all violating $3(w_0-p)\le8s$ in \eqref{eq:q5t}.
\end{proof}

By Lemma A.1 of the supplementary material \cite{Supplement}, for $a\ge1$ none of the following matrices exists:
\[
\begin{array}{ll}
 \BH(25,3^a\cdot11), &\BH(61,19^a\cdot7),\\
 \BH(79,13^a\cdot11),&\BH(85,19^a\cdot11).
\end{array}
\]

The following one-sided prime-power phase results use $A,\alpha,w,R,C,D,F,K,S,\rho$ from Sections \ref{sec:joint} and \ref{sec:detnew}. Write $d=\det H$ and $\beta=\det A/\alpha$; $r$ denotes the number of distinct prime factors of $n$. When $q=3$ put $\omega=\zeta_3$.
\begin{theorem}\label{thm:detlist}
For each pair $(n,p)$ in Table \ref{tab:detlist}, $\BH(n,p^aq)$ does not exist for any positive integer $a$.
\end{theorem}
\begin{table}[htbp]\centering
\caption{Parameters excluded by the determinant residue-class criterion}\label{tab:detlist}
\small\begin{tabular}{rp{.84\linewidth}}\toprule
$q$&$(n,p)$\\\midrule
3&$(44,17),(53,17),(53,29),(83,53),(85,37),(89,29),(89,41)$\\
5&$(156,31),(171,31),(201,41),(259,79),(261,101)$\\
&$(289,59),(316,191),(321,61),(411,131),(411,181)$\\
&$(449,89),(459,79),(471,191),(481,101),(489,139),(499,149)$\\\bottomrule
\end{tabular}
\end{table}
\begin{proof}
Each pair satisfies the prime-factor conditions of Lemma \ref{lem:detres}. The exhaustive enumeration in Section D.2 of the supplementary material \cite{Supplement} gives all multiplicities satisfying \eqref{eq:unified-1}; testing \eqref{eq:detres} then gives no solution. For instance, the unique sorted multiplicity vector for $n=53,p=17$ is $(38,9,6)$ and its cyclic convolution square modulo 17 is $(5,6,10)$. The two solutions $(64,21,0),(66,10,9)$ for $n=85,p=37$ have fourth powers $(14,36,13),(36,14,13)$, respectively, and both are excluded.
\end{proof}

\begin{theorem}\label{thm:relativenorm}
For every $a\ge1$, none of $\BH(59,3\cdot23^a)$, $\BH(331,5\cdot101^a)$ and $\BH(369,5\cdot89^a)$ exists.
\end{theorem}
\begin{proof}
At order 59, $s=12$. As the order of 59 modulo 23 is 11, its order modulo $23^a$ remains odd; since $59\equiv-1\pmod3$ choose a Frobenius power $\tau$ fixing $\zeta_{23^a}$ and conjugating $\zeta_3$. The quotient $\tau(d)/d$ is a root of unity congruent to one modulo $1-\zeta_3$, hence a third root. Moreover $\beta/36^{29}$ is a root of unity since the prime ideals above two and three are self-conjugate. Thus $\rho(\bar\alpha)=X^j\rho(\alpha)$ requires multiplicities modulo 23 invariant under a reflection, but the sole sorted solution $(44,12,3)$ has pairwise distinct entries modulo 23.

Henceforth $q=5$. The two values of $s$ are 46 and 56. Since $\bar\beta/\beta$ is a root of unity, $\rho(\beta)^2\in\F_p^\times\langle X\rangle$. The order of 331 modulo 101 is 100, and 331 is 1 modulo 5. Its decomposition group contains an element $\tau$ of order 100 which fixes $F$, with $\tau(\zeta_{101^a})=\zeta_{101^a}^g$ and $g\not\equiv1\pmod{101}$. The root of unity $\tau(d)/d$ reduces to 1 and thus belongs to $\mu_{101^a}$. Solving a linear congruence for $g-1$, choose $\xi\in\mu_{101^a}$ so that $\xi d$ is fixed by $\tau$. Take $E=K^{\langle\tau\rangle}$ and $D_0=N_{E/F}(\xi d)$; for order 369 take $E=K,\xi=1$ directly. Note that all embeddings above $E$ fixing $F$ come from automorphisms acting only on the $p^a$-th roots; their images in $S$ agree, and $\rho(\xi)=1$. In both cases,
\[
 D_0\overline{D_0}=n^{nm},\qquad \rho(D_0)=\rho(\det A)^m,\qquad
 m=[E:F]=m_0p^{a-1},
\]
where $m_0=1,88$. Put $\sigma(\zeta_5)=\zeta_5^2$; the $\gamma$ in the following table satisfies $\gamma\bar\gamma=\ell$ and is represented by a five-component coefficient vector.
\begin{center}\small
\begin{tabular}{rrlrl}\toprule
$n$&$\ell$&$\gamma$&$k$&$\gamma^k\bmod(p,X^5-1)$\\\midrule
331&331&$(78,60,66,57,68)$&20&$(10,10,97,10,10)$\\
369&41&$(6,10,8,11,4)$&30&$(59,8,8,8,8)$\\\bottomrule
\end{tabular}\end{center}
$\ell$ splits completely in $F$. By cyclically permuting the prime ideals according to $\sigma$, the valuation vector of $\gamma,\sigma\gamma$ can be taken as $(1,1,0,0),(0,1,1,0)$. The vector of $D_0$ has the form $(u,v,M-u,M-v)$, $M=nm$, an integral linear combination of the preceding two vectors and the all-ones vector, with coefficients $u+v-M,v-u,M-v$. At order 369 there is also the inert prime 3, with valuation given by $3^{nm}$. Removing these factors gives a unit all of whose conjugates have modulus 1, hence a root of unity. Therefore $\rho(D_0)^k$ is a scalar times a power of $X$. Since $k$ is even, cancel $\beta$ and use invertibility of Frobenius to get $\rho(\alpha)^{km_0}\in\F_p^\times\langle X\rangle$.

Up to index translations and multiplication by nonzero residues modulo 5, the exhaustive enumeration in Section D.2 of the supplementary material \cite{Supplement} gives unique multiplicity representatives $(208,4,16,51,52)$ and $(205,4,62,10,88)$, respectively. These operations multiply $\rho(\alpha)$ by a power of $X$ or substitute $X\mapsto X^j$ ($j$ nonzero modulo 5), preserving the power criterion for membership in $\F_p^\times\langle X\rangle$. The 20th and 2640th powers of the two representatives give $(67,73,98,17,42)$ and $(36,59,51,44,78)$ respectively; each of these vectors has five pairwise distinct entries. Hence neither is congruent modulo $\Phi_5$ to a nonzero scalar times a power of $X$: such a representation requires at least four equal coefficients (the equivalent test in Lemma \ref{lem:detres}). This is a contradiction.
\end{proof}

\begin{theorem}\label{thm:det7and11}
For every $a\ge1$, none of the following matrices exists:
\[
 \BH(222,7\cdot61^a),\quad \BH(152,11\cdot31^a),\quad
 \BH(323,11\cdot37^a),\quad \BH(359,11\cdot73^a).
\]
\end{theorem}
\begin{proof}
For phase seven, $s=23,\ n=2\cdot3\cdot37$. Each subgroup generated by one of $2,3,37,23$ in the multiplicative group modulo 7 contains 2. Let $\sigma(\zeta_7)=\zeta_7^2$; for every $\ell\mid n$ choose a Frobenius power restricting to $\sigma$ on $F$. Since $\sigma$ fixes every prime ideal above 7 and 23 and $(\beta)$ is supported only at these prime ideals, $\sigma(\beta)/\beta$ is a root of unity. As in Lemma \ref{lem:detres}, applying multiplicative operator $(\sigma-1)^3$ to $\rho(\alpha)$ yields $\pm X^j$. By $\sigma^3=1$ we have $(\sigma-1)^3=-3\sigma(\sigma-1)$. Set $u=\rho(\sigma(\alpha)/\alpha)$; then $u^3\in\{\pm X^j\}$. Furthermore $61^3\equiv-1\pmod7$ and $\alpha\bar\alpha=R$ give $u^{61^3+1}=1$. Because $3\nmid61^3+1$, choose integers $j_1,j_2$ satisfying $3j_1+(61^3+1)j_2=1$; hence $u=(u^3)^{j_1}$, so $u$ also belongs to the group, and $u\sigma(u)\sigma^2(u)=1$ shows that its sign is positive. Therefore the multiplicities modulo 61 are invariant under an affine permutation of slope 2 (the coefficient differences are constant, and equal coefficient sums force the constant to be zero). Such a permutation has two orbits of length three, so at least three entries are congruent. The enumeration in Section D.2 of the supplementary material \cite{Supplement} shows exactly six solutions after translating a maximum entry to zero, all obtained by multiplying the indices of $(129,9,1,7,27,31,18)$ by a nonzero residue. At most two entries are equal modulo 61, a contradiction.

For eleven phases each case has $r\le2$; primes other than 11 dividing $ns$ have even order modulo 11, and primes dividing $R$ have order five modulo 11. Thus the square-residue subgroup fixes $(\alpha)$; its generator acting on $\alpha$ yields a quotient which is a root of unity and congruent to one modulo $1-\zeta_{11}$, hence of positive sign. Multiplicities are invariant under the corresponding affine permutation. Translate its fixed point to zero; the other two orbits consist of residues and nonresidues. Denote the three multiplicities by $A_0,B_0,C_0$ and take $B_0\ge C_0$. Enumerating $0\le B_0\le n/5$ using $A_0+5(B_0+C_0)=n$ and $A_0^2+5(B_0^2+C_0^2)=D$ gives the table below. Put $U=2A_0-B_0-C_0,V=B_0-C_0$.
\begin{center}\small
\begin{tabular}{rrrrrrrrrr}\toprule
$n$&$p$&$s$&$R$&$A_0$&$B_0$&$C_0$&$U\bmod p$&$V\bmod p$&$(U^2-11V^2)\bmod p$\\\midrule
152&31&11&$33\cdot179$&77&8&7&15&1&28\\
323&37&26&$3\cdot4079$&128&26&13&32&13&16\\
359&73&26&$3\cdot8831$&174&33&4&19&29&16\\\bottomrule
\end{tabular}\end{center}
By the quadratic Gauss sum, $2\alpha=U+V\sqrt{-11}$ (with interchangeable signs). Lemma \ref{lem:detres} requires $\rho(\alpha)^4$ to be a scalar times $X^j$. Since it is fixed by the square-residue group, $j=0$. However, the radical coefficient $4UV(U^2-11V^2)$ in $(2\alpha)^4$ is nonzero modulo $p$ in every case, and the radical is invertible and changes sign under conjugation, a contradiction.
\end{proof}

\begin{theorem}\label{thm:modpsqlist}
For every $a\ge1$, none of $\BH(25,3\cdot7^a)$, $\BH(40,3\cdot13^a)$ and $\BH(68,3\cdot29^a)$ exists.
\end{theorem}
\begin{proof}
Take $n=p+3s$; the unique sorted solutions of \eqref{eq:unified-1} are listed below. The final column lists $\ell^{p-1}\bmod p^2$ in ascending order of $\ell$.
\begin{center}\small
\begin{tabular}{rrrlrl}\toprule
$n$&$p$&$s$&$w$&$\alpha$&Congruence values\\\midrule
25&7&6&$(16,9,0)$&$16+9\omega$&43\\
40&13&9&$(27,13,0)$&$27+13\omega$&40,14\\
68&29&13&$(52,13,3)$&$49+10\omega$&30,146\\\bottomrule
\end{tabular}\end{center}
Let $\beta=\det A/\alpha$, $\beta\bar\beta=(3s)^{n-1}$ and $k=6(p-1)$. Each $\ell\mid n$ is 2 modulo 3, so Lemma \ref{lem:modpsq} requires $(\alpha\beta)^k$ to be scalar modulo $p^2$. In the first two cases 2 is inert and 3 ramified; hence $\beta^k$ is an invertible scalar, whereas
\[
 (16+9\omega)^{36}\equiv15+21\omega\pmod{49},\qquad
 (27+13\omega)^{72}\equiv14+91\omega\pmod{169}.
\]
At order 68, $13=(4+\omega)(3-\omega)$; thus $\beta=\epsilon(1-\omega)^{67}(4+\omega)^i(3-\omega)^{67-i}$, $0\le i\le67,\epsilon^6=1$. Representing the two coefficients modulo 841 gives $\alpha^{168}=(30,174)$, $(4+\omega)^{168}=(126,102)$, $(3-\omega)^{168}=(24,739)$. The factor $(1-\omega)^{168}$ is an invertible scalar. Applying $(u,v)(c,d)=(uc-vd,ud+vc-vd)$ to the 68 possible values $(30,174)(126,102)^i(24,739)^{67-i}$, all second components are nonzero (attachment \texttt{arithmetic.py}), a contradiction.
\end{proof}

\begin{theorem}\label{thm:31}
For each $a\ge1$, $\BH(31,3\cdot13^a)$ does not exist.
\end{theorem}
\begin{proof}
Suppose the matrix exists. Take $n=31,p=13,s=6$; the unique sorted multiplicities of \eqref{eq:unified-1} are $(24,4,3)$. By a common color translation and conjugation if necessary, the common multiplicities are 24, 4, and 3, respectively; these operations preserve orthogonality and difference multiplicities. Let $B,E$ be the indicator matrices of colors 1 and 2, respectively. Expand the Gram matrix of $A=J+(\omega-1)B+(\omega^2-1)E$ and compare real and imaginary parts to obtain
\begin{equation}\label{eq:31gram}
 BE^T=EB^T,\qquad BB^T+EE^T+BE^T=6I+J .
\end{equation}
Consequently the nonzero supports of any two rows either meet in one point of the same color or meet in exactly two points, with intersections of types $E,B$ and $B,E$ respectively. The same holds for columns.

Fix row 30 (numbering from zero) and denote its seven nonzero columns by $E_i$ and $B_j$ ($0\le i<3,0\le j<4$). Two $E$ columns or two $B$ columns intersect only in row 30; each pair $E_i,B_j$ also intersects in a unique row where the entries are respectively $B,E$. Consequently in these seven fixed columns, after permuting rows, each $E_i$ column has two other rows occurring only in $E_i$, each $B_j$ column has three other rows occurring only in $B_j$, and the remaining twelve rows are determined by pairs $(i,j)$ with $E,B$ in columns $B_j,E_i$. These exhaust the 30 rows. The other 24 columns have zero in row 30.
For each column to be added, choose three $E$ entries and four other $B$ entries in the first 30 rows. There are 32328 candidates satisfying \eqref{eq:31gram} with the seven fixed columns. Each covers 30 ordered pairs of distinct rows: same-color nonzero positions cover both directions, and different-color positions cover only the direction from $E$ to $B$. After fixing seven columns, 720 ordered pairs remain uncovered. By \eqref{eq:31gram} every valid completion must cover each ordered pair exactly once. Successively choose an uncovered ordered pair with the fewest available candidates, traverse all compatible candidates covering that pair, and eliminate branches with repeated coverage. This enumerates only a necessary condition: if no exact cover exists, neither can the original matrix exist. Program \texttt{repro31.cpp} gives the node counts $1,912,77040,649728,266976,0$; the fifth level is empty, so the remaining 24 columns cannot be completed. The fixed columns, complete enumeration and logs are in the proof of Theorem 5.15 of the supplementary material \cite{Supplement}. This necessary projection condition holds for any $a$.
\end{proof}

\begin{theorem}\label{thm:55}
For each $a\ge1$, $\BH(55,7\cdot13^a)$ does not exist.
\end{theorem}
\begin{proof}
Write $H_{ij}=\zeta_{13^a}^{x_{ij}}\zeta_7^{y_{ij}}$, $n=55=13+6\cdot7$. After normalization, the $y$ difference on $P$ vanishes. The common multiplicities of the seven-phase projection satisfy $\sum w_i=55,\sum w_i^2=1081,\sum_i w_iw_{i-r}=324$ ($r=1,2,3$). Enumerating nonincreasing seven-tuples of nonnegative integers, placing the maximum at zero and permuting the remaining six entries, gives only $w=(31,2,2,6,2,6,6)$ and its reflection; take the former.

Group by $x$ differences. Each group contains $d$ positions of type $Q$ and $e$ positions of type $P$, with $0\le d\le6,e=0,1$. The type $k$ of a nonempty group is $d$ ($e=1$) or $6+d$ ($e=0$). Denote type parameters by $d_k,e_k$ and let $m_k(i)=d_k+e_k[i=0]$, with $[P]$ an indicator. Let $M_{ab}$ count columns whose two rows have $y$ values $a,b$ in the group. Define analogous quantities for column pairs. For $[f]_k$, sum over all $k$-type groups of all ordered distinct row and column pairs, divide by $110$, and average over the maps $y\mapsto hy$ preserving $w$ ($h=1,2,4$). Define
\[
 N_k=[1]_k,\quad F^k_{ab}=[M_{ab}]_k,\quad
 T^k_{abcu}=[M_{ab}(M_{cu}-[(a,b)=(c,u)])]_k.
\]
Each quantity lies in $[0,55^3]$: for a fixed row pair, the total ordered distinct-column pairs in the groups is at most $55\cdot54$. We have $T^0=0$. For a fixed type, $F$ permits exchange of the two rows; $T$ permits exchange of the rows or columns independently; color indices may simultaneously be multiplied by 2. The following five classes of equations correspond to items 2 through 6 of the accompanying material:
\[
\begin{gathered}
 \sum_kd_kN_k=54\cdot6,\qquad \sum_k F^k_{ab}=w_a(w_b-[a=b]),\\
 \sum_a F^k_{a,a-i}=m_k(i)N_k,\qquad
 \sum_c T^k_{ab,c,c-i}=(m_k(i)-[a-b=i])F^k_{ab},\\
 \sum_kT^k_{abcu}=\sum_kT^k_{acbu}.
\end{gathered}
\]
The first four equations follow from counting within classes; the last follows because the rectangle condition $x_{ij}-x_{i'j}-x_{ij'}+x_{i'j'}=0$ is invariant under transpose. Since transposition need not preserve group size, sum over all types. For any $\mathcal U\subseteq\F_7^2$ and integer $j$, substitute $C_1=\sum_{(a,b)\in\mathcal U}M_{ab}$ into $-(C_1-j)(C_1-j-1)\le0$ to obtain relation 7.
\[
 2j\sum_{(a,b)\in\mathcal U}F^k_{ab}
 -\sum_{(a,b),(c,u)\in\mathcal U}T^k_{abcu}-j(j+1)N_k\le0.
\]
The accompanying program \texttt{BH55.py} encodes sets by $\sum_{(a,b)\in\mathcal U}2^{7a+b}$. Move variables on the right of each equality to the left, weight by the recorded 545 integer multipliers (inequality multipliers are nonnegative), and collect like terms. The sum of all negative coefficients on the left is $-2112$ and the right-hand side is $-9999999999956$. The variable bounds force the left-hand side to be at least $-2112\cdot55^3=-351384000$, a contradiction. Complete material and integer verification are in the proof of Theorem 5.16 of the supplementary material \cite{Supplement}; no linear programming solver is required.
\end{proof}

\subsection{Determination of finite parameters}\label{sec:finnew}\label{sec:fin100}

\begin{proposition}\label{thm:finite}
Let $p>5$ be prime, $1\le s<p$, $n=p+5s<500$. There are 3,876 pairs $(p,s)$, among which at least 3,847 admit no $\BH(n,5p^a)$ for any $a\ge1$. The criteria employed in this proposition leave 29 pairs unexcluded.
\end{proposition}
\begin{proof}
If the corresponding matrix exists, \eqref{eq:unified-1} implies there are nonnegative integer multiplicities $(a_0,\ldots,a_4)$ satisfying
\begin{equation}\label{eq:five}
 \sum_i a_i=n,\quad \sum_i a_i^2=n^2-4s(n-1),\quad
 \sum_i a_ia_{i+1}=s(n-1).
\end{equation}
Because $C_1=C_4,C_2=C_3$ and $\sum_t C_t=n^2$, this is equivalent to all multiplicity equations. Sections A.4 and D.2 of the supplementary material \cite{Supplement} give an exhaustive enumeration. The two original independent enumerations \texttt{check5.cpp} and \texttt{q5.cpp} each yield solutions for 84 parameter pairs. The original projected determinant criterion excludes 23 even orders, and the classical determinant condition excludes another six odd orders, leaving 55. Both criteria hold for arbitrary $a$: the even-order condition involves only the fifth cyclotomic field, and for odd orders, a power of $-1$ modulo $5p$ lifts to modulo $5p^a$ by taking its $p^{a-1}$th power.

Among the remaining 55 pairs, the five-phase part of Theorem \ref{thm:detlist} excludes 16, Theorem \ref{thm:relativenorm} excludes 2 and Corollary \ref{cor:q5linear} excludes 9. The first and third selections overlap only at $(n,p)=(316,191)$. Their union has size 26, giving $3876-55+26=3847$ in total. See the accompanying program \texttt{residue.py} for recalculation and Table 3 of supplementary material \cite{Supplement} for the complete list of 29 remaining pairs.
\end{proof}

\begin{corollary}\label{cor:five}
Let $p>5$ be primes, $1\le s\le15$ and $s<p$. Except for the three pairs in Table \ref{tab:five}, $\BH(p+5s,5p^a)$ does not exist for any $a\ge1$.
\end{corollary}
\begin{proof}
Theorem \ref{thm:q5linear} gives $p\le\max\{6s,19s/3-6\}=6s$ when existence holds, so $n\le11s\le165<500$. Among the remaining cases of Proposition \ref{thm:finite}, those with $s\le15$ are exactly the following:
\end{proof}
\begin{table}[htbp]\centering
\caption{Parameters for $1\le s\le15$ not excluded by the listed criteria}\label{tab:five}
\begin{tabular}{rrrrl}\toprule
$n$&$p$&$s$&$5p$&Vectors satisfying the multiplicity equations\\\midrule
37&7&6&35&$(21,4,4,4,4)$\\
77&17&12&85&$(45,8,8,8,8)$\\
78&23&11&115&$(50,7,7,7,7)$\\\bottomrule
\end{tabular}
\end{table}

For the 273 pairs with prime $p>3$, $2\le s<p$ and $n=p+3s\le100$, Section D.1 of the supplementary material \cite{Supplement} first excludes 249 pairs. The three-phase part of Theorem \ref{thm:detlist} and the order-59 case of Theorem \ref{thm:relativenorm} exclude another eight pairs, and Theorems \ref{thm:modpsqlist} and \ref{thm:31} exclude another four. This gives 261 exclusions, all for arbitrary positive integer $a$. Twelve pairs remain after this screening:
\[
\begin{gathered}
 (43,39),(49,39),(49,57),(56,51),(56,87),(67,57),\\
 (70,129),(71,69),(80,69),(89,141),(91,93),(97,93).
\end{gathered}
\]
Of the 162 pairs in main Tables A and B in Section D.1 of the supplementary material \cite{Supplement}, 158 were previously excluded; Theorem \ref{thm:55} also excludes $(55,91)$, leaving only $(53,77)$, \allowbreak $(74,77)$ and $(90,91)$. These two ranges are disjoint and thus exclude 420 pairs in total; this is not the final list of open cases for other phases of order at most 100. The complete parameter index records 4727 excluded pairs, including 1068 with $n\le100$ and 306 with $n,h\le100$. These are counts within the index, not counts of original results or a complete parameter spectrum; see Appendix D of the supplementary material \cite{Supplement} and the parameter index for literature attribution and coverage of each entry. The case $(13,15)$ is reported inconsistently between versions of \cite{Lampio} and is not counted as an independent new result.

\section{\texorpdfstring{Nonexistence of $\BH(2p+3s,3p^a)$}{Nonexistence of BH(2p+3s,3p(a))}}\label{sec:twoP}

We retain the ternary projection and row and column class notation of Section \ref{sec:three-class}.

\subsection{\texorpdfstring{The case $s=2$}{The case s=2}}

\begin{theorem}\label{thm:twomain}
For each prime $p\ge5$ and positive integer $a$, $\BH(2p+6,3p^a)$ does not exist.
\end{theorem}
\begin{proof}
Suppose the stated matrix exists.

$s=2$, so $n>12$ and \eqref{eq:twogram} holds. Distances within a class are four, and across classes $n-2$. Let $m$ be the maximum row-class size. For $p\ge7$, $m\ge8$ except when $p=7,m=7$. In the exceptional case $n=20$ and class sizes are $7,7,6$. The matrix $G$ in \eqref{eq:twogram} has rank at most two, trace 40, and sum of second-order principal minors $3(7\cdot7+2\cdot7\cdot6)=399$. Thus $\det(AA^*)=6^{18}(36+2\cdot6\cdot7\cdot20+3\cdot7^2\cdot133)=6^{18}3^2\cdot17\cdot139$, contradicting that the valuation at 17 in an Eisenstein-integer norm is even.

For any eight ternary words with every pairwise difference containing exactly two ones and two $-1$, deletion of constant columns leaves precisely sixteen columns, each with exactly one non-majority entry. Translate columns so the first word vanishes, and permute columns so the second word is $(1,1,2,2)$ (omitting identically zero columns). Each additional word has support size four and intersects the second word's support at least twice, so it introduces at most two new columns. Extensions with the same column-vector multiset are related by permutations preserving the existing words; retain one representative, making enumeration exhaustive. The three leaves produced by \texttt{eight.py} satisfy the assertion. Applying it to any eight rows shows that when $m\ge8$ each column also has at most one non-majority entry. Relative to the majority, each row changes exactly two positions, with pairwise disjoint supports. The row exponent sums being equal in $\F_3$ imply that the two modified symbols in each row have either the same orientation (which may be positive) or opposite orientations.

For $p=5$, additionally check $m=6,7$. Using the enumeration above and allowing row permutations and column translations gives 13 and seven candidate representatives covering all possible maximum classes, respectively. Append zero columns to length 16. Differences of external words with existing words must have multiplicities $(2,7,7)$. Let such external words be vertices of a graph, joining two if their difference multiplicities are $(2,7,7)$ or $(12,2,2)$. Any completion yields a clique of size $16-m$.

In the search, greedily color the current candidate vertices, taking pairwise nonadjacent vertices successively as a color class until all candidates are colored. A clique contains at most one vertex from each color class. Thus if $t$ more vertices are needed and the coloring has fewer than $t$ colors, the branch cannot complete. Enumerate vertices from largest to smallest color index; upon choosing a vertex, recurse only among its unprocessed neighbors, otherwise delete it. The largest remaining color index bounds clique size, so no pruning discards a possible completion. Program \texttt{test16.py} searches each candidate and finds the required clique size only in two representatives with $m=7$; both have at most one non-majority entry per column. The original enumeration and programs are in the proof of Theorem 6.2 of English supplement \cite{Supplement}. Thus assume $m\ge7$ with two modified positions per row and pairwise disjoint supports. Theorem 2.9 of \cite{BCNS} already excludes $\BH(16,15)$, not counted as new; the following lifting applies to any $a\ge1$.

First examine the projection's structure. Translate each column so the modal symbols of the largest class become zero. Each of the $m$ rows $B_j$ is nonzero only on its own pair of columns, and there are $L=n-2m$ remaining columns, $0\le L\le m$. Write $e=(1,-1)$. The inner product of any external row $r$ with $B_j$ is $-p$, so
\[
 (\omega^u-1)\omega^{-r_{j,+}}+(\omega^v-1)\omega^{-r_{j,-}}
\]
is independent of $j$, where $(u,v)$ are the two changed symbols of $B_j$. For changes in opposite directions, exchange the columns within each pair to make $(u,v)=e$. Since $r-B_j$ has multiplicities $(2,p+2,p+2)$ and $B_j$ changes just two positions, $r$ has at most four zeros and at most $p+4<2m$ of either nonzero symbol.

If $(u,v)=(1,1)$, the constant requires the unordered values of every pair to agree, so they can only be $\{1,-1\}$. In the remaining $L$ columns the three symbol multiplicities are $(1,L/2-1,L/2)$ and $L>0$. There are $m+L$ external rows in two classes $C,D$ (each class has size at most $m$). Encode orientations of pairs by binary words and reverse the orientations of class $D$. Then the between-class orientation distance is at most 1 because two original rows of different classes agree in exactly two positions. If neither class has constant orientation, each has at most two distinct orientations (radius-1 balls about distinct binary words intersect in at most two points). The space spanned jointly by the within-class projected row differences of the two classes has dimension at most $L+2$, but equation \eqref{eq:twogram} makes it exactly $|C|+|D|-2=m+L-2$, a contradiction. Thus assume class $D$ has fixed orientation; the row differences on the remaining $L$ columns have dimension $|D|-1\le L-1$. As $|D|\ge L$, $|D|=L$. The square matrix $V$ on those remaining columns satisfies $VV^*=6I+(L-6)J$, $V\mathbf1=\alpha\mathbf1$ and $\alpha=1+(L/2-1)\omega+(L/2)\omega^2\ne0$. Consequently
\[
 (L^2-6L+12)/4=|\alpha|^2=6+L(L-6),
\]
requires $L^2-6L+4=0$, which is impossible.

If $(u,v)=e$, the constant divided by $\omega-1$ equals $\omega^{-r_{j,+}}-\omega^{-1-r_{j,-}}$. If nonzero, both entries are uniquely determined and constant in each pair; the upper bounds on zero and nonzero multiplicities exclude a zero entry and equal signs. Removing $-e$, which would make the constant zero, leaves $e$ in every pair; call this a $T$ row. If zero, each pair is one of $-e,(1,0),(0,-1)$; call this an $F$ row. Difference with $B_j$ merely swaps the entries of the $j$-th pair, so the full row has exactly two zeros and at most two pairs departing from $-e$. Any two $F$ rows agree in at least $2(m-4)>2$ places, hence are in the same class; similarly $T$ rows share a class. Thus the number of $T$ rows is $t\ge L$. If $L>0$, the remaining $L$ columns of each $T$ row contain equal numbers of $1,-1$; the Gram matrix of the corresponding real binary vectors is $8I_t+(L-8)J_t$, of rank at most $L-1$. Since $t\ge L$, necessarily $t=L$ and $8+t(L-8)=0$, contradicting that $L$ is positive and even. Thus $L=0$, $m=p+3$; all $T$ rows coincide and $t\le1$.

Every $F$ row has two pairs departing from $-e$, one of each $(1,0),(0,-1)$. Any two rows have distance four, so their two-element sets of departure positions, if distinct, meet in exactly one point of identical type; if equal, their types must be exchanged and a third row cannot exist. Since $m-t\ge m-1>3$, the two-element sets are pairwise intersecting and distinct, hence have a common point and number at most $m-1$. Thus $t=1$. Conjugating and exchanging within each pair if needed, take common point zero of type $(1,0)$. Put $k=p+2$, and index column pairs $0,\ldots,k$; row $T$ is identically $e$, $B_j$ takes $e$ only at $j$, and $F_i$ takes $(1,0),(0,-1)$ at $0,i$, respectively, with all others $-e$ ($1\le i\le k$).

We lift over the finite field. Over $\F_p$ first normalize row sums of $x$ to zero and translate columns so row $T$ vanishes. Since the row sum of $T$ was zero, all row sums remain zero. For every pair of rows, the sum of $x$ differences in columns with specified $y$ difference is zero: in each long cycle the sum of $x$ differences vanishes modulo $p$, the two 3-cycles contribute equally at the three specified values, and the total sum is zero. Hence each vanishes. All following calculations take place in $\F_p$. Denote pair $j$ of $B_i$ by $(a_{ij},b_{ij})$, with $d_i=a_{ii}$. Comparing with $T$ yields $b_{ii}=-d_i,\sum_{j\ne i}a_{ij}=\sum_{j\ne i}b_{ij}=0$; comparing $B_i,B_j$ where $y$ difference is one yields $b_{ij}=a_{ji}-d_i-d_j$. Thus $\sum_{j\ne i}a_{ji}=d_i+\sum_jd_j$. Summing over $i$ and using $k=p+2$ gives $4\sum_jd_j=0$, hence $\sum_{j\ne i}a_{ji}=d_i$.

Comparing $F_i,F_h$ where the $y$ difference is one shows all $F$ rows have equal sums within each positively indexed pair, and likewise within pair zero. Denote pair $j$ of $F_i$ by $(c_{ij},z_j-c_{ij})$, with $\sum_j z_j=0$. Comparisons with $T,B_0,B_i,B_j$ ($j\ne0,i$) at positions of zero $y$ difference, respectively $\{0+,i-\},\{0+,i+\},\{0-,i-\},\{0-,i+\}$, give
\[
\begin{aligned}
 c_{i0}&=c_{ii}-z_i,&c_{ii}+c_{i0}&=a_{0i}+d_0,\\
 z_0-2c_{i0}&=a_{0i}-2d_i-d_0,&z_i+z_0&=a_{ji}+a_{0j}-d_j-d_0.
\end{aligned}
\]
Thus $a_{0i}=d_i+(z_i+z_0)/2$ and $a_{ji}=z_i+(z_0-z_j)/2+d_0$. Using $\sum_{i=1}^kd_i=-d_0,\sum_{i=1}^kz_i=-z_0$ and $k\equiv2\pmod p$ gives
\[
 0=\sum_{i=1}^k a_{0i}=-d_0+(k-1)z_0/2,\quad
 -a_{j0}=\sum_{i\ne0,j}a_{ji}
 =-z_0-z_j+(k-1)((z_0-z_j)/2+d_0).
\]
Thus $z_0=2d_0,a_{j0}=3z_j/2$. The off-diagonal sum in column zero is $d_0$, yielding $-3z_0/2=d_0$, i.e. $d_0=z_0=0$. The sum in positively indexed column $i$ yields $d_i+2z_i=d_i$, hence $z_i=0$. Thus $c_{i0}=c_{ii}=d_i/2$. Comparing with $T$ where $y$ difference is one gives $\sum_{j\ne0,i}c_{ij}=d_i/2$; comparing with $B_0$ at the same difference gives $-d_i=d_i$. All $d_i,a_{ij},b_{ij}$ vanish. Finally comparing with $B_j$ at difference one ($j\ne0,i$) gives $2c_{ij}=0$. Thus after normalization every $x$ vanishes modulo $p$. If $a>1$, reduce the exponent of $p$ and repeat; if $a=1$, only three phases remain, contradicting $3\nmid n$.
\end{proof}

\subsection{\texorpdfstring{The case $s\ge3$}{The case s>=3}}

\begin{theorem}\label{thm:twocol}
For each triple $(p,s,n)$ in Table \ref{tab:twocol} ($p\ge5$ prime, $3\le s<p$, $n=2p+3s$), $\BH(n,3p^a)$ does not exist for any positive integer $a$.
\end{theorem}
\begin{proof}
In each case $n>6s$. First enumerate the nonincreasing partitions of $n=m_1+m_2+m_3$ satisfying $m_1\le\lfloor(s+1)^2-2s/3\rfloor$. Group by $z$ and use equation \eqref{eq:twodet} to test the Eisenstein integer norm: every prime factor of $(3s)^{n\bmod2}(9s^2+6psn+3p^2z)$ congruent to 2 modulo 3 must have even exponent. For each row-class partition, choose $f$ from the positive entries of partitions in the same group whose largest entry is at most $m_1$.

For each row class, enumerate all triples of nonnegative multiplicities of sum $m_r$. For the first class one may take $u_1\ge v_1\ge w_1$ (the three colors can be permuted using scalar multiplication and conjugation). Filter using \eqref{eq:twoE} and \eqref{eq:twoX}, compute $f$ from \eqref{eq:moment1} and check its admissibility, then test \eqref{eq:moment2}. Table 2 of the supplementary material \cite{Supplement} gives partition counts $A_0,A_1$ before and after the norm test and configuration counts $B_1,B_2$ after imposing the first and second moments. The multiplicities of the two classes remain distinct in the enumeration even when $m_2=m_3$. Integer arithmetic in the accompanying program \texttt{columns.py} yields $B_2=0$ for all cases; none is possible.
\end{proof}
\begin{table}[htbp]\centering\small
\caption{Twenty parameter sets excluded by the column multiplicity criterion}\label{tab:twocol}
\begin{tabular}{rrr|rrr}\toprule
$s$&$p$&$n$&$s$&$p$&$n$\\\midrule
3&11&31&5&23&61\\
3&13&35&5&29&73\\
4&11&34&5&31&77\\
4&17&46&5&37&89\\
4&19&50&5&41&97\\
4&23&58&6&29&76\\
5&11&37&6&37&92\\
5&13&41&6&41&100\\
5&17&49&8&37&98\\
5&19&53&11&29&91\\\bottomrule
\end{tabular}
\end{table}

\begin{corollary}\label{cor:twofam}
For each prime $p\ge11$ and any positive integer $a$, neither $\BH(2p+9,3p^a)$ nor $\BH(2p+15,3p^a)$ exists. If $p\ne13$, then $\BH(2p+12,3p^a)$ also does not exist.
\end{corollary}
\begin{proof}
For $s=3,5,4$, Corollary \ref{cor:two-bound} excludes $p\ge17,43,29$ respectively; all primes satisfying the hypotheses below these bounds appear in Table \ref{tab:twocol}.
\end{proof}

\newpage
\section{\texorpdfstring{Partial determination of $\BH(n,26)$}{Partial determination of BH(n,26)}}
\begin{corollary}\label{cor:odd26}
Let $s$ be a nonnegative integer, let $a_1,\ldots,a_s$ be positive integers and put $R=\prod_{i=1}^s(2^{12a_i}+1)$ (empty product 1). Then $\BH(15R,26)$ does not exist. Moreover, let $M=2^{12a}+1$ with $a$ a positive integer. If $k$ is a positive odd integer, then $\BH(M^k,26)$ does not exist.
\end{corollary}
\begin{proof}
Let $\omega=\exp(2\pi\mathrm i/13)$. If $H\in\BH(n,26)$ exists, then $\Delta=\det H\in\Z[\omega]$ and $\Delta\overline\Delta=n^n$.

For $n=15R$, $2^{12}\equiv1\pmod5$ gives $v_5(n)=1$. Since $5^2\equiv-1\pmod{13}$, the prime 5 is unramified in $\Q(\omega)$ and all primes above it are self-conjugate. The classical determinant norm condition gives, for every prime ideal $\mathfrak p$ above 5,
$2v_{\mathfrak p}(\Delta)=v_{\mathfrak p}(n^n)=n$, contradicting that $n$ is odd.

When $n=M^k$ and $k$ is positive and odd, $n\equiv2^k\pmod{13}$. In $\Z[\omega]/(1-\omega)\cong\F_{13}$ conjugation is the identity, so $n^n$ must be a nonzero square. But $2^6\equiv-1\pmod{13}$ and $k,n$ are both odd; thus $(n^n)^6\equiv2^{6kn}\equiv-1\pmod{13}$, a contradiction.
\end{proof}

Combining classical norm obstructions with known existence constructions gives the following complete determination; the sufficiency direction is not claimed as an independent construction result.

\begin{theorem}\label{thm:26iff}
Let $a$ be a positive integer and $b,k$ nonnegative integers, and put $M=2^{12a}+1$. Then $\BH(2^bM^k,26)$ exists if and only if $b\ge1$ or $k$ is even.
\end{theorem}
\begin{proof}
Necessity follows from Corollary \ref{cor:odd26}. For sufficiency we use known complex conference matrix constructions, doubling and square-order constructions.

If $b\ge1$, put $Q=2^{12a}$. Since $13\mid Q-1$, Berman's generalized weighing matrix construction \cite{Berman,Egan} gives a matrix of order $M=Q+1$ whose nonzero entries belong to $\mu_{13}$, having $Q$ nonzero entries in each row and column and row Gram matrix $QI_M$ (take construction parameters $t=2$, $r=Q-1$ and $d=13$). A column permutation moves the unique zero entry of each row onto the diagonal, giving a complex conference matrix $C$ satisfying $CC^*=C^*C=QI_M$.

Following the block form of conference matrix doubling \cite{Dita}, direct multiplication gives
\[
L=\begin{pmatrix}I_M&C\\-C^*&I_M\end{pmatrix},\qquad LL^*=MI_{2M}.
\]
If $H\in\BH(n,26)$ with $n$ positive and even, simultaneously reorder rows and columns of the direct sum of $n/2$ copies of $L$ according to the $M$ indices. This gives a matrix $W$ divided into $M\times M$ blocks of order $n$. Its diagonal blocks are $I_n$, and its off-diagonal blocks are
$\bigoplus_{r=1}^{n/2}\left(\begin{smallmatrix}0&C_{ij}\\-\overline{C_{ji}}&0\end{smallmatrix}\right)$.
Each block is monomial with nonzero entries in $\mu_{26}$, and $WW^*=MI_{Mn}$. Thus the entries of $W(I_M\otimes H)$ belong to $\mu_{26}$ and its row Gram matrix is $MnI_{Mn}$; it belongs to $\BH(Mn,26)$. Starting from $\BH(2^b,26)$ (the Kronecker product of $b$ real Hadamard matrices of order two), iterate $k$ times.

If $b=0$ and $k$ is even, take the order-one matrix when $k=0$. For $k>0$ and any prime divisor $\ell$ of $M$, $2^{12a}\equiv-1\pmod\ell$ gives
\[
v_2(\ord_\ell(2))=v_2(12a)+1\ge3.
\]
Thus $\ell\equiv1\pmod8$, i.e., $\ell\ge17$. The square-order construction of \cite{SWX} gives the threshold $(2-1)(13-1)-1=11$ for $h=26$; consequently $\BH(\ell^2,26)$ exists. For each prime factor $\ell$ take the Kronecker product of $kv_\ell(M)/2$ copies of that matrix, and take the Kronecker product of the resulting matrices. This gives $\BH(M^k,26)$.
\end{proof}

\section{Conclusion and further research}

We have studied the nonexistence of Butson-type Hadamard matrices, combining decompositions of vanishing sums of roots of unity, phase projections, determinant norms, joint difference counting and rank constraints over finite fields to establish general nonexistence criteria.

For phases that are products of two distinct prime powers, we proved that for any distinct primes $p,q$ and positive integers $a,b$,
$
\mathrm{BH}(p+q,p^aq^b)
$ 
do not exist. Further, for distinct primes $p>q\ge5$ and $1\le s<p$, we studied matrices of order $p+sq$, excluding all parameters with $1\leq s\leq4$ and giving nonexistence results and exceptional ranges for $s=5,6$. For $s\geq7$, we proved that existence requires
$
p\leq(s-3)^2+3.
$ 
For $q=5$ a stronger linear upper bound holds, and we established a uniform asymptotic upper bound in $s$. For phases with a prime power on one side, when $p\ge5$ is prime and $a$ is a positive integer, we proved the nonexistence of $\mathrm{BH}(2p+6,3p^a)$ and established necessary conditions for general parameters, excluding further specific parameter pairs. The row and column classes of three-phase projections and associated finite-field lifting provide new proofs for several specific orders. Moreover, combining determinant norm conditions and existing constructions gives a necessary and sufficient existence condition for an infinite parameter family of phase 26.

The results show that combining vanishing-sum decompositions with row and column structures yields restrictions not obtained directly from traditional determinant norm conditions. Common multiplicities and their cyclic autocorrelations, congruences over cyclotomic fields, and rank constraints over finite fields provide complementary approaches to nonexistence for different products of prime-power phases.

Several questions remain worthy of study: to resolve the exceptional parameters still open for $s=5,6$ and further improve general upper bounds; to investigate optimality of necessary existence conditions for products of two distinct prime-power phases and obtain a more complete classification; and to extend the projection and rank methods to higher phases, including cases such as $\mathrm{BH}(32,7^a5^b)$ that are not fully determined. Such work would further develop the existence and nonexistence theory of Butson-type Hadamard matrices.

\section*{Data and code availability}
The complete proofs, index of 4727 parameter pairs, fixed inputs, verification programs, exact certificates and replay logs are provided in the English supplementary material \cite{Supplement} (V1.1.1). The archived crosswalk uses the numbering of version 1.5; proofs can be located using the unchanged TeX labels, in the file
\begin{center}
\nolinkurl{indices/BH_Main_Proof_Correspondence_EN.csv}.
\end{center}
The detailed basis of the finite-range counts in Section 4 is given in Section 7 and Appendix D of the English supplementary material \cite{Supplement}; Theorem \ref{thm:26iff} follows its Corollary 7.3. Programs verify the corresponding finite steps only and do not replace the analytic arguments. We cite the concept DOI of the archive throughout.
\begingroup\small\linespread{1.0}\selectfont\raggedright

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\setlength{\parskip}{0pt}

\bibitem{BBS} T. Banica, J. Bichon and J.-M. Schlenker, Representations of quantum permutation algebras, J. Funct. Anal. 257 (2009), 2864--2910. DOI: 10.1016/j.jfa.2009.04.013.
\bibitem{Brock} B. W. Brock, Hermitian congruence and the existence and completion of generalized Hadamard matrices, J. Combin. Theory Ser. A 49 (1988), 233--261. DOI: 10.1016/0097-3165(88)90054-4.
\bibitem{Butson} A. T. Butson, Generalized Hadamard matrices, Proc. Amer. Math. Soc. 13 (1962), 894--898. DOI: 10.2307/2034082.
\bibitem{BCNS} W. Bruzda, D. Czifra, I. Nagy and F. \SzoName{}, Power projections, Gram structures, and finite-field lifting of Butson Hadamard matrices, preprint, 2026, arXiv:2611.24322v1.
\bibitem{CMS} D. Czifra, M. Matolcsi and F. \SzoName{}, A nonexistence criterion and new constructions for Butson Hadamard matrices, J. Algebraic Combin. 64 (2026), article 29. DOI: 10.1007/s10801-026-01584-x; arXiv:2511.11230 (preprint v1).
\bibitem{deLauney} W. de Launey, On the non-existence of generalized weighing matrices, Ars Combin. 17A (1984), 117--132.
\bibitem{Egan} R. Egan, A survey of complex generalized weighing matrices and a construction of quantum error-correcting codes, Discrete Math. 348 (2025), 114201. DOI: 10.1016/j.disc.2024.114201.
\bibitem{EtTaoui} B. Et-Taoui, A note on complex conference matrices, Finite Fields Appl. 91 (2023), 102251. DOI: 10.1016/j.ffa.2023.102251.
\bibitem{Haagerup} U. Haagerup, Orthogonal maximal abelian $*$-subalgebras of the $n\times n$ matrices and cyclic $n$-roots, in Operator Algebras and Quantum Field Theory, International Press, 1997, 296--322.
\bibitem{HS} G. Hiranandani and J.-M. Schlenker, Small circulant complex Hadamard matrices of Butson type, European J. Combin. 51 (2016), 306--314. DOI: 10.1016/j.ejc.2015.05.010;arXiv:1311.5390v4.
\bibitem{Lampio} P. H. J. Lampio, P. R. J. {\latinfont Ö}sterg{\latinfont å}rd and F. \SzoName{}, Orderly generation of Butson Hadamard matrices, Math. Comp. 89 (2020), 313--331. DOI: 10.1090/mcom/3453; public preprint arXiv:1707.02287; publication information at Aalto University Research Portal.
\bibitem{LL} T. Y. Lam and K. H. Leung, On vanishing sums of roots of unity, J. Algebra 224 (2000), 91--109. DOI: 10.1006/jabr.1999.8089.
\bibitem{SchmidtDescent} B. Schmidt, Cyclotomic integers and finite geometry, J. Amer. Math. Soc. 12 (1999), 929--952. DOI: 10.1090/S0894-0347-99-00298-2.
\bibitem{SWX} B. Schmidt, D. Q. Wong and Q. Xiang, Constructions of Butson Hadamard matrices invariant under Abelian $p$-groups, J. Combin. Theory Ser. A 181 (2021), 105433. DOI: 10.1016/j.jcta.2021.105433.
\bibitem{Supplement} Xi Ge and Zihong Tian, Nonexistence of Butson-Type Hadamard Matrices with Two Prime-Power Phases: Supplementary Proofs and Verification Materials (English Edition), version 1.1.1, Zenodo, 2027. DOI: \href{https://doi.org/\SupplementDOI}{\SupplementDOI}.
\bibitem{TZ} W. Tadej and K. {\latinfont Życzkowski}, A concise guide to complex Hadamard matrices, Open Systems \& Information Dynamics 13 (2006), 133--177. DOI: 10.1007/s11080-006-8220-2.
\bibitem{Washington} L. C. Washington, Introduction to Cyclotomic Fields, 2nd ed., Springer, 1997.
\bibitem{Winterhof} A. Winterhof, On the non-existence of generalized Hadamard matrices, J. Statist. Plann. Inference 84 (2000), 337--342. DOI: 10.1016/S0378-3758(99)00147-0.
\bibitem{Berman} G. Berman, Families of generalized weighing matrices, Canad. J. Math. 30 (1978), 1016--1028. DOI: 10.4153/CJM-1978-086-8.
\bibitem{Dita} P. Di\c{t}\u{a}, Circulant conference matrices for new complex Hadamard matrices, preprint, 2011, arXiv:1107.1338.
\end{thebibliography}
\end{document}